\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,65,97}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  pdftitle={Positive sectional curvature on S2 times CP2},
  pdfauthor={Kefeng Liu and Hao Xu}]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{Positive sectional curvature on \(S^2\times \mathbb{CP}^2\)}
\author{Kefeng Liu \and Hao Xu}
\date{}
\begin{document}
\maketitle
\vspace{-2.1em}
\begin{abstract}
We construct a metric of positive sectional curvature on
\(S^2\times\mathbb{CP}^2\) by shrinking the fibers of the projection
onto \(S^2\) and varying the horizontal metric near the two singular
orbits of the \(\mathrm{SO}(3)\)-action on \(\mathbb{CP}^2\).
Let \(M\) be a closed connected smooth four-manifold. Suppose that
\(\pi_1(M)\) is finite and that the second Betti number of the
universal cover of \(M\) is at most one. We prove that
\(S^2\times M\) admits a metric of strictly
positive sectional curvature.
\end{abstract}

\section{The curvature theorem}

Brendle and Hung~\cite{BH} answered Hopf's question by constructing
a metric of positive sectional curvature on \(S^2\times S^2\).
Fang and Wu~\cite{FW} gave a second-variation proof and an explicit
metric. Li, Petersen and Wulle~\cite{LPW} constructed a positively
curved metric on \(S^{15}\times S^{15}\). We
\cite[Corollary~1.2]{LX1} constructed positive metrics on \(S^2\times S^n\) and
\(S^2\times\mathbb{RP}^n\) for all \(n\ge2\). In \cite{LXYau,LXKPT} we
give negative answers to the finiteness questions of Yau and of
Kapovitch-Petrunin-Tuschmann.

Write \(b_2\) for the second rational Betti number and \(\widetilde M\)
for the universal cover. Throughout, manifolds are smooth, closed and
connected unless specified otherwise.

\begin{theorem}\label{curvature}
Suppose that \(M^4\) has finite fundamental group and
\(b_2(\widetilde M)\le 1\). Then \(S^2\times M\) admits a metric of
strictly positive sectional curvature. In particular, if \(M^4\)
admits a metric of positive sectional curvature, it suffices to assume
\(b_2(\widetilde M)\le 1\).
\end{theorem}

The geometric input for the case \(b_2(\widetilde M)=1\) is the
following result.

\begin{theorem}\label{cpmetric}
The standard smooth product \(S^2\times\mathbb{CP}^2\) admits a
Riemannian metric of strictly positive sectional curvature.
\end{theorem}

\begin{proposition}\label{simplemodels}
Let \(M\) be a closed connected smooth four-manifold with finite
fundamental group and \(b_2(\widetilde M)\le 1\). Then
the pair \((b_2(\widetilde M),\pi_1(M))\) takes one of three
values. In each case there is a simple homotopy equivalence
\(f\colon M\to X\), where
\[
X=
\begin{cases}
S^4,             & (b_2(\widetilde M),\pi_1(M))=(0,1),\\
\mathbb{RP}^4,   & (b_2(\widetilde M),\pi_1(M))=(0,C_2),\\
\mathbb{CP}^2,   & (b_2(\widetilde M),\pi_1(M))=(1,1).
\end{cases}
\]
\end{proposition}

In the second coordinate, \(1\) denotes the trivial group and
\(C_2\) the cyclic group of order two.
\[
\begin{array}{cccc}
\toprule
b_2(\widetilde M)&\pi_1(M)&X&\text{Diffeomorphism for every integer }q\ge 2\\
\midrule
0&1&S^4&S^q\times M\cong_{\mathrm{diff}} S^q\times S^4\\
0&C_2&\mathbb{RP}^4&S^q\times M\cong_{\mathrm{diff}} S^q\times\mathbb{RP}^4\\
1&1&\mathbb{CP}^2&S^q\times M\cong_{\mathrm{diff}} S^q\times\mathbb{CP}^2\\
\bottomrule
\end{array}
\]
For every \(q\ge2\), the diffeomorphisms in the last column
follow from Proposition~\ref{simplemodels} and Corollary~\ref{homeo}.
Indeed \(S^4\) and \(\mathbb{CP}^2\) are orientable and
\(w_2(\mathbb{RP}^4)=0\). For Theorem~\ref{curvature} we take
\(q=2\) and pull back a positively curved metric from
\(S^2\times X\) along the resulting diffeomorphism.

For a positively curved \(M^4\), the Betti number condition
is equivalent to \(\chi(M)\le3\) in the orientable case and
to \(\chi(M)=1\) in the nonorientable case. Indeed, Synge's
theorem applied to \(M\) or to its orientation double cover
gives \(|\pi_1(M)|=1\) or \(2\), respectively. Now
\(2+b_2(\widetilde M)=\chi(\widetilde M)=|\pi_1(M)|\chi(M)\),
and in the second case \(b_2(\widetilde M)\) is even.

For the first two rows, we use the metrics on \(S^2\times S^4\)
and \(S^2\times\mathbb{RP}^4\) given by
\cite[Theorem~1.1, \(m=1\)]{LX4}. 

Sections~\ref{stabilization}--\ref{square} prove the smooth
stabilization theorem. We realize the normal invariant by
a family of degree-one sphere maps and extend the maps over
disks to apply Wall's \(\pi\)-\(\pi\) theorem.
In Sections~\ref{criterion}--\ref{finish} we construct the
metric of Theorem~\ref{cpmetric}. A curvature estimate on the
regular orbits is uniform up to the singular orbits, where
a change in the horizontal metric supplies the missing
positive term. Section~\ref{identify} proves
Proposition~\ref{simplemodels} and deduces
Theorem~\ref{curvature}.

The smooth structure matters in the middle row.
For example, if \(Q\) is the Cappell--Shaneson
exotic real projective four-space \cite{CS,BT}, we obtain
\[
 S^2\times Q\ \cong_{\mathrm{diff}}\ S^2\times\mathbb{RP}^4 .
\]
Thus \(S^2\times Q\) admits a metric of strictly positive sectional
curvature without any curvature hypothesis on \(Q\) itself.

\medskip

\noindent{\bf Disclosure of AI assistance.}
GPT was used as an assistive tool for literature search
and proof development.
The authors take full responsibility for all content of this paper.

\section{Smooth stabilization}\label{stabilization}

Write \(\mathbb F_2=\mathbb Z/2\). For a homotopy equivalence
\(f\colon M^4\to X^4\), let \(a(f)\in[X,G/O]\) be its smooth
normal invariant. Here \(G/O\) is the homotopy fiber of
\(BO\to BG\), where \(G\) is the stable space of homotopy
self-equivalences of spheres. The map \(BO\to BG\) sends a
stable real vector bundle to its stable spherical fibration. Thus a normal invariant records a
stable bundle difference together with a fiber homotopy
trivialization of the associated stable spherical fibration.
We use Whitney sum as the group operation on \([X,G/O]\).
Let \(u(f)\in H^2(X;\mathbb F_2)\) be the image of \(a(f)\)
under the second Postnikov projection of \(G/O\).
This is the codimension-two Kervaire--Arf invariant. Indeed,
the forgetful map \(G/O\to G/\mathrm{TOP}\) induces an
isomorphism on \(\pi_2\), and the second Postnikov projection
of \(G/\mathrm{TOP}\) represents the class \(k_2\)
of \cite[Sections~1.5 and~2]{Khan}. The normal invariant is
defined for any homotopy equivalence. We impose simplicity
in the stabilization theorem below.

\begin{theorem}\label{stable}
Let \(f:M^4\to X^4\) be a simple homotopy equivalence.
\begin{enumerate}
\item If \(u(f)^2=0\), then \(S^q\times M\) and \(S^q\times X\)
are diffeomorphic for all \(q\ge2\).
\item For \(q\ge3\) the conclusion holds for every such \(f\).
\end{enumerate}
In each case there is a diffeomorphism of
\(D^{q+1}\times M\) onto \(D^{q+1}\times X\) whose restriction
gives the indicated diffeomorphism. The latter is homotopic to a
map covering \(f\) that has degree one on each sphere.
\end{theorem}

\begin{corollary}\label{homeo}
If \(M^4,X^4\) are homeomorphic, then \(S^q\times M\) and
\(S^q\times X\) are diffeomorphic for every \(q\ge 2\).
The same conclusion holds
if there is a simple homotopy equivalence \(M\to X\) and either
\begin{enumerate}
\item \(X\) is orientable, or
\item \(w_2(X)=0\).
\end{enumerate}
\end{corollary}

A homeomorphism has zero Whitehead torsion by Chapman's
topological invariance theorem \cite{Chapman}. Its topological
normal invariant is zero, so \(u(f)=0\). Thus the first assertion
needs only the degree-four part of the realization argument below.
We prove the other assertions in Section~\ref{square}.
We use the four-dimensional surgery obstruction only as a
necessary condition on a homotopy equivalence. The surgery
theorem producing a diffeomorphism will be applied to a manifold
of dimension at least seven.

\section{From a family of sphere maps to a diffeomorphism}

Let \(E_q=\operatorname{Map}_*^{\,1}(S^q,S^q)\) be the space of
based degree-one self-maps with the identity as base point.
Write \(SG\) for the degree-one component of \(G\).
Stabilization followed by the map of the homotopy fiber sequence
gives
\[
             E_q\longrightarrow SG\longrightarrow G/O .
\]
For a finite complex \(X\), denote the image of
\([X,E_q]\to[X,G/O]\) by \(A_q(X)\). It is a subgroup.
Indeed, under composition \(E_q\) is a connected topological
monoid of CW type. The shear map
\((a,b)\mapsto(a,a\circ b)\) on \(E_q\times E_q\) is a
homotopy equivalence. It is a map over the first factor and
on each fiber it is homotopic to the identity, since \(a\)
can be joined to the identity. The homotopy exact sequences
of the projections and Whitehead's theorem give the assertion.
Applying \([X,-]\) shows that every family has a right inverse
up to homotopy, so \([X,E_q]\) is a group. Stabilization
respects composition, which agrees stably with the fiberwise
smash product. The map \(SG\to G/O\) takes this operation
to Whitney sum \cite[Section~2, (2.5)]{BKS}. Suspending a
family also gives \(A_q(X)\subset A_{q+1}(X)\).

\begin{lemma}\label{disk}
Let \(f:M^n\to X^n\) be a simple homotopy equivalence with
\(n\ge 4\), and let \(q\ge 2\). If \(a(f)\in A_q(X)\), then
\(D^{q+1}\times M\) and \(D^{q+1}\times X\) are diffeomorphic
as manifolds with boundary. On the boundary one can take a
diffeomorphism homotopic to
\begin{equation}\label{map}
 S^q\times M\longrightarrow S^q\times X,\qquad
 (z,m)\longmapsto (b_{f(m)}(z),f(m))
\end{equation}
for a continuous family \(b\colon X\to E_q\).
\end{lemma}

\begin{proof}
Put \(P=D^{q+1}\times X\) and \(d=n+q+1\ge7\).
We use the smooth simple structure set of pairs
\(\mathcal S^s(P)\) in which the boundary is free to move.
The relevant part of the surgery sequence is
\[
 L^s_{d+1}(\pi_1 P,\pi_1\partial P)
 \longrightarrow\mathcal S^s(P)\xrightarrow{\,a\,}[P,G/O]
 \longrightarrow L^s_d(\pi_1 P,\pi_1\partial P).
\]
Here and below we use the orientation character pulled back
from \(X\). Since \(q\ge2\), the boundary is connected and its
inclusion induces an isomorphism of fundamental groups. The
relative groups at both ends vanish by Wall's \(\pi\)-\(\pi\)
theorem \cite[Theorem~3.3 and Chapter~10]{Wall}, as in
\cite[Section~2]{BKS}. In particular the only structure with
zero normal invariant is the class of the identity. By the
definition of this structure set, a simple homotopy equivalence
of pairs representing that class is homotopic through maps
of pairs to a diffeomorphism. No boundary map is prescribed.

Given a family \(b\), write \(H_b(z,x)=(b_x(z),x)\) on
\(\partial P=S^q\times X\). Extend it by radial cones to a map of pairs
\(\overline H_b:P\to P\). This is a homotopy equivalence on
the boundary by the homotopy sequences of the sphere bundles,
and on \(P\) it is homotopic as an absolute map to the identity
by straight-line interpolation in the disk. Both inclusions
of boundaries are cofibrations, so these equivalences give
a homotopy equivalence of pairs. To check simplicity on the
boundary, triangulate \(X\). Over a closed simplex contract the
family to a single map and then to the identity through degree-one
maps. Throughout this homotopy the base point in the simplex
is left fixed, so the preimage of its boundary is preserved.
The relative torsion on each simplex is therefore zero.
The sum formula for Whitehead torsion over the skeleta
\cite{Mil} gives zero torsion on the boundary. The product
formula likewise gives simplicity of \(\mathrm{id}\times f\)
on the disk and sphere products.

We next compute the invariant of the cone map. Let
\(i\colon S^q\times X\hookrightarrow P\) be the inclusion
and \(j(x)=(z_0,x)\) the section at the base point of the sphere.
By restriction of normal data to the boundary,
\(i^*a(\overline H_b)=a(H_b)\)
\cite[proof of Proposition~10.2]{BKS}. Since \(i\circ j\)
is a homotopy inverse of \(P\to X\), the class corresponding
to \(a(\overline H_b)\) in \([X,G/O]\) is exactly \(j^*a(H_b)\).
We show that as \(b\) varies these classes fill \(A_q(X)\),
without any triviality assumption on \(TX\).

Here is the duality calculation on the boundary. Write
\(X^{-TX}\) for the normal Thom spectrum desuspended by the
ambient dimension, and \(\mathbb S\) for the sphere spectrum.
Use the stable framing of the sphere given by the boundary
of the disk. Then
\[
 (S^q\times X)^{-T(S^q\times X)}
          \simeq \Sigma^{-q}S^q_+\wedge X^{-TX} .
\]
The subscript \(+\) adds a disjoint base point. The stable
normal isomorphism for \(H_b\) may be chosen to be the
identity in the framed sphere coordinates and in the \(X\)
bundle. By the normal invariant description in
\cite[Section 2]{MTW}, \cite[Claim 9.1]{BKS}, its lift to
stable cohomotopy is dual to the Thom map following the
collapse map. More precisely one applies the Thom map covering
\(H_b\) to the stable fundamental class
\[
        \mathbb S\longrightarrow
        \Sigma^{-q}S^q_+\wedge X^{-TX} .
\]
The class is the smash product of the two collapse classes.
Use the stable splitting
\(\Sigma^{-q}S^q_+\simeq\Sigma^{-q}\mathbb S\vee\mathbb S\)
given by the base point \(z_0\) and the augmentation.
The component of the sphere collapse in the first summand
is its framed bordism class, which is zero for the bounding
framing. Its component in the second summand has degree one.
Under duality, restriction along \(j\) applies the collapse
to the normal sphere of \(z_0\) on this factor. It vanishes
on the first summand since \(\pi_{-q}^S=0\), and has degree
one on the second with compatible frames. Thus it is the
projection onto the second summand.

Since \(b_x(z_0)=z_0\), passing to this summand after the
Thom map acts on the \(X\) collapse class by the fiberwise
degree-one map \(b_x\) in a trivial suspended coordinate.
By Atiyah duality \cite{Atiyah}, this is precisely the stable
cohomotopy element represented by the family
\(S^q\wedge X_+\to S^q\), \((z,x)\mapsto b_x(z)\).
To see the action explicitly, suspend the Thom diagonal
\(X^{-TX}\to X_+\wedge X^{-TX}\) by \(S^q\) and evaluate
the family on the first two factors of
\(S^q\wedge X_+\wedge X^{-TX}\). This is the formula for capping the fundamental
class with that cohomotopy element. The argument uses the
normal bundle of \(X\) itself and requires no framing or
orientation of \(X\). Projecting to \([X,G/O]\) proves
the image assertion. A convention using the inverse stable
trivialization gives the same subgroup.

Finally let \(F=\mathrm{id}_{D^{q+1}}\times f\).
Its stable normal data are pulled back from \(f\), since the
disk contributes the same trivial summand on both sides.
Hence \(a(F)\) corresponds to \(a(f)\). The composition law
\cite[Corollary~2.6]{MTW} gives
\[
 a(\overline H_b\circ F)
 =a(\overline H_b)+(\overline H_b^*)^{-1}a(F)
 =a(\overline H_b)+a(F).
\]
For the first equality one may apply the law on the closed
boundary and use the split injection \(i^*\). The second
uses the absolute homotopy \(\overline H_b\simeq\mathrm{id}_P\).
Since \(A_q(X)\) is a subgroup containing \(a(f)\), we can
choose \(b\) with \(a(\overline H_b)=-a(F)\). The first
paragraph now gives a diffeomorphism of pairs. Restricting
the homotopy to the boundary gives \eqref{map}.
\end{proof}

\section{Realizing the normal invariant in low dimensions}

We use the following classical homotopy calculations
\cite{Bott,Adams,Toda}. With \(\eta_2:S^3\to S^2\) the Hopf
map and \(\eta_i=\Sigma^{i-2}\eta_2\), write \(\eta\) for
the stable class. Then
\begin{align*}
 \pi_4(S^2)&=\mathbb Z/2\{\eta_2\eta_3\},&
 \pi_5(S^2)&=\mathbb Z/2\{\eta_2\eta_3\eta_4\},\\
 \pi_5(S^3)&=\mathbb Z/2\{\eta_3\eta_4\},&
 \pi_6(S^3)&=\mathbb Z/12,\\
 \pi_2^S&=\mathbb Z/2\{\eta^2\},&
 \pi_3^S&=\mathbb Z/24\{\nu\},\qquad
                    \eta^3=12\nu,\qquad \pi_4^S=0 .
\end{align*}
The stable \(J\)-homomorphism is an isomorphism in dimension
one and is onto in dimension three. By Bott periodicity,
\(\pi_1(O)=\mathbb Z/2,\ \pi_2(O)=0,\ \pi_3(O)=\mathbb Z\).
The map \(\pi_0(O)\to\pi_0(G)\) identifies the sign of the
determinant with the degree. The exact sequence of
\[
                O\longrightarrow G\longrightarrow G/O
                  \longrightarrow BO\longrightarrow BG
\]
therefore gives
\begin{equation}\label{low}
  \pi_1(G/O)=0,\quad \pi_2(G/O)=\mathbb Z/2,\quad
  \pi_3(G/O)=0,\quad \pi_4(G/O)=\mathbb Z .
\end{equation}
The second homotopy group comes from \(\eta^2\). The fourth
maps to the subgroup \(24\mathbb Z\) in \(\pi_4(BO)=\mathbb Z\).

\subsection{The degree-two class}

\begin{lemma}\label{lift}
Let \(X\) be a closed connected four-manifold and
\(u\in H^2(X;\mathbb F_2)\).
If \(u^2=0\), some element of \(A_2(X)\) has second Postnikov
class \(u\). If \(X\) is nonorientable, every \(u\) is the
second Postnikov class of an element of \(A_3(X)\).
\end{lemma}

\begin{proof}
For \(q=2,3\), let \(Y_q\) be the simply connected cover
of \(E_q\), using CW models. Translation from the component of
the constant map to that of the identity in \(\Omega^q S^q\)
is a homotopy equivalence. Concretely, pinch the sphere into
two spheres and use the given map on one and the identity
on the other. This description commutes up to homotopy with
suspension, since the suspended pinch is again a pinch up to
homotopy. Hence for \(i\ge2\) we have
\[
 \pi_i(Y_q)=\pi_{q+i}(S^q),
\]
with suspension on the right corresponding to the suspension
of families on the left. This use of loop-space translation
identifies homotopy groups only. The group operation used
to define \(A_q(X)\) is composition.

In each case the generator of \(\pi_2(Y_q)\) stabilizes to
\(\eta^2\), so \(Y_q\to G/O\) is an isomorphism on \(\pi_2\)
by \eqref{low}. Its composite with the second Postnikov projection
is the Postnikov map \(Y_q\to K(\mathbb F_2,2)\).
A map \(X\to K(\mathbb F_2,2)\) representing \(u\) therefore
lifts to \(Y_q\) if the pullback of
\[
 \kappa_q^{\mathrm{Post}}\in
 H^4(K(\mathbb F_2,2);\pi_3(Y_q))
\]
vanishes. Indeed the third Postnikov stage has fiber
\(K(\pi_3(Y_q),3)\), and the remaining obstructions have degree
at least five. The coefficient system is constant because the
base of this fibration is simply connected.

For \(q=2\), the coefficient group is \(\mathbb Z/2\).
The indicated cohomology group is generated by \(t^2\), where
\(t\) is the degree-two fundamental class \cite{Serre}.
Thus \(u^2=0\) suffices. In fact
\(\kappa_2^{\mathrm{Post}}=t^2\). If it were zero, the
nonzero class on \(\mathbb{CP}^2=S^2\cup_{\eta_2}D^4\)
would lift to \(Y_2\). Its restriction to the bottom sphere
would be the generator of \(\pi_2(Y_2)\). After translation
and adjunction, the obstruction to extending this generator
over the four-cell is
\[
 (\eta_2\eta_3)\circ\Sigma^2\eta_2
       =\eta_2\eta_3\eta_4\ne0\quad\text{in }\pi_5(S^2),
\]
a contradiction.

Suspension \(E_2\to E_3\) lifts to the simply connected covers,
is an isomorphism on \(\pi_2\) and induces a homomorphism
\(\mathbb Z/2\to\mathbb Z/12\) on \(\pi_3\).
Naturality, with the second Postnikov stages identified by
this isomorphism, takes \(\kappa_2^{\mathrm{Post}}\) to
\(\kappa_3^{\mathrm{Post}}\) by that coefficient homomorphism.
For a nonorientable closed connected four-manifold, let
\(\mathbb Z^{w_1}\) denote its integral orientation system.
For every constant abelian coefficient group \(B\), duality gives
\[
 H^4(X;B)\cong H_0(X;B\otimes\mathbb Z^{w_1})\cong B/2B .
\]
The second isomorphism takes coinvariants, since some loop
acts by \(-1\). These identifications are natural in \(B\).
The image of \(1\in\mathbb Z/2\) in \(\mathbb Z/12\) is
either \(0\) or \(6\), both zero modulo \(2(\mathbb Z/12)\).
Thus the induced homomorphism in degree four vanishes and
every \(u\) lifts to \(Y_3\). In either case compose the lift
with \(Y_q\to E_q\to G/O\) to obtain the required class.
\end{proof}

\subsection{The remaining degree-four class}

\begin{lemma}\label{top}
Let \(X\) be a closed connected four-manifold and
\(d\in[X,G/O]\) have zero second Postnikov class.
\begin{enumerate}
\item If \(X\) is orientable and the associated stable real
bundle has zero first Pontryagin class, then \(d=0\).
\item If \(X\) is nonorientable, then \(d\in A_2(X)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(C\) be the homotopy fiber of
\(G/O\to K(\mathbb F_2,2)\). By \eqref{low}, \(C\) is
three-connected and \(\pi_4(C)=\mathbb Z\).
A nullhomotopy of the degree-two class lifts \(d\) to \(C\).
Since \(X\) has dimension four, \([X,C]\cong H^4(X;\mathbb Z)\)
via the fourth Postnikov projection. Let \(c\) classify the
chosen lift. The map \(\pi_4(C)\to\pi_4(G/O)\) is an
isomorphism and its composite with the map to \(\pi_4(BO)\)
has image \(24\mathbb Z\). The quaternionic Hopf bundle
generates the stable real bundles over \(S^4\) and has
first Pontryagin number \(\pm2\). Hence \(p_1\) evaluates
on a generator of \(\pi_4(C)\) as \(\pm48\).
By the Hurewicz theorem this determines the pulled-back
class in \(H^4(C;\mathbb Z)\), so on \(X\) we obtain
\(p_1=\pm48c\). For orientable \(X\),
\(H^4(X;\mathbb Z)\cong\mathbb Z\), and \(p_1=0\) forces
\(c=0\), hence \(d=0\).

For nonorientable \(X\) we have \(H^4(X;\mathbb Z)=\mathbb Z/2\).
Multiplication by two is zero on this group, so exactness
for \(0\to\mathbb Z\xrightarrow{2}\mathbb Z\to\mathbb F_2\to0\)
makes the Bockstein
\(\beta:H^3(X;\mathbb F_2)\to H^4(X;\mathbb Z)\) surjective.
Choose \(v\) with \(\beta v=c\). Use the Moore space
\[
                  P=S^3\cup_{2}D^4 .
\]
It can be taken to be the four-skeleton of \(K(\mathbb F_2,3)\),
since it has the required homotopy groups through degree
three and one can kill higher homotopy by cells of dimension
at least five. By cellular approximation a classifying map
for \(v\) factors up to homotopy through \(l:X\to P\).
If \(v_P\) generates \(H^3(P;\mathbb F_2)\), then
\(\beta v_P\) generates \(H^4(P;\mathbb Z)=\mathbb Z/2\),
as is seen from the cellular coboundary \(2\).
Thus \(c=l^*(\beta v_P)\). By the classification of maps
to \(C\) just used, the chosen lift of \(d\) is homotopic
to the composite of \(l\) with a map \(P\to C\).
It suffices to show that every class in \([P,G/O]\)
comes from \(E_2\).

For \(B=G/O,SG,\mathrm{SO}\), the cofiber sequence gives
\[
 \pi_4(B)\xrightarrow{2}\pi_4(B)\longrightarrow [P,B]
       \longrightarrow\pi_3(B)\xrightarrow{2}\pi_3(B).
\]
We may use based classes here since the targets are connected
\(H\)-spaces. Using \eqref{low} and the stable stems above yields
\begin{align*}
 [P,G/O]&\cong \operatorname{coker}
                 (2:\pi_4(G/O)\to\pi_4(G/O))=\mathbb Z/2,\\
 [P,SG]&\cong \ker(2:\pi_3^S\to\pi_3^S)=\{0,12\nu\},\\
 [P,\mathrm{SO}]&=0 .
\end{align*}
The last equality uses \(\pi_4(\mathrm{SO})=0\) and
\(\pi_3(\mathrm{SO})=\mathbb Z\). The kernel of
\([P,SG]\to[P,G/O]\) is the image of \([P,\mathrm{SO}]\)
by the fibration sequence. Thus this map is injective and,
since both groups have order two, an isomorphism.
On the bottom \(S^3\) of \(P\) take the element in
\(\pi_3(E_2)\) corresponding to \(\eta_2\eta_3\eta_4\).
It has order two, so extends across the degree-two
attaching map. The stabilization of the extension restricts
on \(S^3\) to \(\eta^3=12\nu\ne0\).
It gives the required nonzero class. This proves the second
assertion.
\end{proof}

It is important here to extend over the Moore space before
projecting to \(G/O\). The image on the bottom sphere alone
is zero in \(\pi_3(G/O)\). The extension realizes the
degree-four class.

\section{The square of the codimension-two invariant}\label{square}

\begin{lemma}\label{zerosquare}
If \(f:M^4\to X^4\) is a homotopy equivalence of closed
smooth manifolds, then \(u(f)^2=0\) whenever \(X\) is orientable
or \(w_2(X)=0\).
\end{lemma}
\begin{proof}
Put \(u=u(f)\). Identify the topological normal invariant
with the two coordinates
\[
 (u,l)\in H^2(X;\mathbb F_2)\times H^4(X;\mathbb Z)
\]
given by \(k_2,\ell_4\) on the fourth Postnikov stage of
\(G/\mathrm{TOP}\). We use the characteristic class formulas
in \cite[Section~1.5, (1.0.4)--(1.0.6)]{Khan}.
In these formulas the Kirby--Siebenmann difference evaluated
on the mod-two fundamental class is
\(\langle (l\bmod 2)-u^2,[X]_2\rangle\).
Both manifolds are smooth, so this number vanishes.
Since evaluation identifies \(H^4(X;\mathbb F_2)\) with
\(\mathbb F_2\), we obtain \(u^2=l\bmod 2\).
If \(X\) is orientable, orient \(M\) so that \(f\) has degree
one. Then
\[
 \langle l,[X]\rangle
   =(\operatorname{sign}(M)-\operatorname{sign}(X))/8=0,
\]
because \(f^*\) preserves the intersection pairing. Thus \(l=0\)
and the first assertion follows.

Now let \(X\) be nonorientable. Write \(C_2^-\) for \(C_2\)
with its generator acting on \(\mathbb Z\) by \(-1\), and
let \(w\colon X\to BC_2\) classify the orientation cover.
The orientation character of \(X\) is the pullback along
\(w\) of this sign character. We can therefore apply the
four-dimensional characteristic class formula directly with
target group \(C_2^-\) and classifying map \(w\)
\cite[Proposition~3.6 and Remark~3.7]{Davis},
\cite[Section~3]{Khan}. Choose the identification of orientation
systems for which \(f\) has degree one. Its surgery obstruction
is zero since \(f\) is a homotopy equivalence, and remains
zero after changing groups by the orientation character.
The formula gives
\begin{equation}\label{surgeryprojection}
       0= I_0\big(w_*(l\frown[X])\big)
           +\kappa_2\big(w_*(u\frown[X]_2)\big)
              \quad\text{in } L_4^h(\mathbb Z[C_2]^-).
\end{equation}
Here \([X]\) uses the integral orientation system, so
\(w_*(l\frown[X])\) belongs to \(H_0(BC_2;\mathbb Z^-)\).
The second term uses constant mod-two coefficients. The map
\(\kappa_2:H_2(BC_2;\mathbb F_2)\to L_4^h(\mathbb Z[C_2]^-)\)
is an isomorphism \cite[Proposition~4.11]{Khan}. We need this
fact only for the target group \(C_2^-\). In particular we
make no injectivity assumption for the fundamental group of \(X\).

For clarity we check that the ordinary signature summand
\(I_0\) is zero for this group, as also recorded in
\cite[p.~651]{HKT}. It factors by induction
from \(L_4^h(\mathbb Z)\), generated by the \(E_8\) form.
The mod-two augmentation \(\mathbb Z[C_2]^-\to\mathbb F_2\)
preserves involutions. Its map on \(L_4^h\) is injective since
the source has order two \cite[Theorem 13A.1]{Wall} and the
map is nonzero. Indeed, for the group generator \(s\), so that
\(\bar s=-s\), take the quadratic form with matrix
\[
                    \begin{pmatrix}s&1\\0&s\end{pmatrix}.
\]
Its symmetrization is the hyperbolic matrix, so it is
nonsingular. Its reduction has polynomial \(x^2+xy+y^2\)
of Arf invariant one and is therefore nonzero in the Witt
group over \(\mathbb F_2\).
The reduction of the \(E_8\) form has Arf invariant zero.
In a simple-root basis its polynomial is
\(\sum_i x_i^2+\sum_{i\sim j}x_ix_j\), with edges of the
\(E_8\) diagram. To count the signs \((-1)^{Q(x)}\)
for this polynomial \(Q\), fix the central vertex \(c\).
Let \(T_k(c)\) sum the signs contributed by an arm of length
\(k\), including its edge to \(c\). We have \(T_0(c)=1\).
Summing over the vertex adjacent to \(c\) gives
\[
 T_{k+1}(c)=T_k(0)+(-1)^{1+c}T_k(1).
\]
For \(k=1,2,4\) the pairs \((T_k(0),T_k(1))\) are
\((0,2),(-2,2),(-4,-4)\), respectively.
The sign sum is therefore
\(\sum_{c=0}^1(-1)^cT_1(c)T_2(c)T_4(c)=16\).
A nonsingular quadratic form in eight variables over
\(\mathbb F_2\) has sign sum \((-1)^{\operatorname{Arf}(Q)}2^4\),
as is seen by taking an orthogonal sum of symplectic planes.
Thus the induced \(E_8\) class reduces to zero, and injectivity
proves \(I_0=0\).

Thus \(w_*(u\frown[X]_2)=0\). Pairing with the square of the
degree-one generator of \(BC_2\) gives
\(\langle w_1(X)^2u,[X]_2\rangle=0\).
The Wu formula now gives
\[
  \langle u^2,[X]_2\rangle
      =\langle (w_2(X)+w_1(X)^2)u,[X]_2\rangle
      =\langle w_2(X)u,[X]_2\rangle .
\]
This vanishes under the second hypothesis, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stable} and Corollary~\ref{homeo}]
If \(u(f)^2=0\), use Lemma~\ref{lift} at level two.
If \(u(f)^2\ne0\), Lemma~\ref{zerosquare} shows \(X\)
is nonorientable, so we may use Lemma~\ref{lift} at level
three. In either case let \(a_0\) be the resulting class
in \(A_q(X)\), suspending if necessary. The second Postnikov
class is additive, so
\[
                           d=a(f)-a_0
\]
has zero second class. Indeed, the second Postnikov projection
is additive because addition on the simply connected space
\(G/O\) induces addition on \(\pi_2\), hence on its second
Postnikov stage. The class of the bundle associated with
\(a_0\) is trivial by exactness of \(SG\to G/O\to BO\).
In the orientable case choose orientations so that \(f\)
has degree one. For a homotopy inverse \(g\colon X\to M\),
the bundle difference associated with \(a(f)\) is
\(g^*\nu_M-\nu_X\), where \(\nu_M,\nu_X\) are the stable
normal bundles. The signature theorem gives
\[
 \langle p_1(g^*\nu_M-\nu_X),[X]\rangle
    =3\big(\operatorname{sign}(X)-\operatorname{sign}(M)\big)=0 .
\]
Thus \(p_1\) vanishes in \(H^4(X;\mathbb Z)\), and
\(d=0\) by Lemma~\ref{top}.
For nonorientable \(X\), the same lemma gives \(d\in A_2(X)\).
Thus \(a(f)\in A_q(X)\) in all asserted cases and
Lemma~\ref{disk} proves the theorem. The corollary follows
as indicated after its statement and by Lemma~\ref{zerosquare}.
\end{proof}

\section{A curvature test with a variable horizontal metric}
\label{criterion}

We now begin the proof of Theorem~\ref{cpmetric}. We use the
deformed two-sphere of Liu and Xu~\cite[Section~2]{LX23} and
adapt the estimates for regular orbits in their sphere
construction~\cite[Sections~8--13]{LX4}. We give all the
calculations needed for the projective plane here.

On \(S^2\times\mathbb{CP}^2\) we shrink the fibers of the first
projection using an isometric connection. For planes approaching
a mixed plane, minimization over the horizontal tilt produces a
negative square. We retain it in the curvature test below. A change
of the vertical metric contributes a second derivative along a
lifted base geodesic. A change of the horizontal metric contributes
a Hessian along a fiber geodesic.

The regular \(\mathrm{SO}(3)\)-orbits in \(\mathbb{CP}^2\) have
codimension one. After rescaling the three components of angular
momentum, the limiting vertical velocity is normal to the orbit.
In a suitable frame the remaining moment is \(M_0p_1p_2\), where
\(p\) is the base point and \(M_0\) is signed normal speed.
The estimate in Section~\ref{regular} is uniform up to the two
singular orbits, although the frame itself ceases to be determined
there. In Section~\ref{finish} we cut off the dependence on that
frame near the singular orbits and use the fiber Hessian to retain
strict positivity.

Let \((B,g)\) be a closed oriented surface of Gaussian curvature
\(K>0\), and let \((F,\gamma)\) be closed with positive sectional
curvature. A connection on \(B\times F\) is called isometric if
its parallel maps are isometries for \(\gamma\). For a positively
oriented \(g\)-orthonormal base frame \((b,w)\), let
\(\mathcal F=-[b^H,w^H]^V\), where the superscripts denote
horizontal lift and vertical projection. This expression is
tensorial in \(b,w\). A flag consists of a base point with
such a frame, a fiber point \(y\) and a vector \(v\in T_yF\).
To differentiate a function of a flag, follow the base geodesic
with initial velocity \(b\), parallel translate \(b,w\) by
the Levi-Civita connection, and transport \(y\) by the given
connection and \(v\) by the differential of its parallel map.
Denote this derivative by \(D\), and put
\[
                         f=\gamma(\mathcal F(y),v).
\]
Let \(T\) be a smooth vertical symmetric covariant two-tensor and
let \(U\) be a smooth real function on the total space. The metric
we use has orthogonal connection splitting and blocks
\begin{equation}\label{metric}
 g_t^H=(1-t^2 U/2)g,\qquad
 g_t^V=t\gamma-t^2 T/2,\qquad t>0 .
\end{equation}
For sufficiently small \(t>0\) these blocks are positive definite
by compactness. We write \(T\) also for \(T(v,v)\), and take
all unscaled lengths in the auxiliary metric \(g\oplus\gamma\)
on the connection splitting.

\begin{proposition}\label{test}
If for all such frames and all \(v\ne0\)
\begin{equation}\label{ineq}
 f^2-K^{-1}(Df)^2+D^2T+\operatorname{Hess}_{\gamma}U(v,v)>0,
\end{equation}
then \(g_t\) has strictly positive sectional curvature for all
sufficiently small \(t>0\). The Hessian differentiates only in
the fiber.
\end{proposition}

\begin{proof}
Use Fermi coordinates \((s,q)\) about the base geodesic and
transport \(\gamma\)-normal coordinates \(z\) on the fiber first
along the geodesic and then along the \(q\)-curves. Write
\(g=j^2 ds^2+dq^2\), so \(j=1,\ j_q=0,\ j_{qq}=-K\) on \(q=0\).
The lifts are \(\partial_s+B_s,\partial_q\). By construction
\(B_s(s,0,z)=0\) for all \(s,z\), and
\(-[\partial_s+B_s,\partial_q]=\partial_q B_s=\mathcal F\)
on \(q=0\). In these coordinates
\[
 g_t=(1-t^2U/2)(j^2ds^2+dq^2)
     +h_{ij}(dz^i-B_s^i ds)(dz^j-B_s^j ds),
 \qquad h=t\gamma-t^2T/2.
\]
The matrix of \(\gamma\) is independent of \(s,q\) since
the parallel maps are isometries. On \(q=0\) the constant
fiber coordinates represent precisely the transport defining
\(D\). At the center the first derivatives of \(\gamma\) vanish
and the inverse vertical block is \(t^{-1}\gamma^{-1}+O(1)\).

At the center use constant coordinate vectors \(X=\partial_s\),
\(Y=\partial_q\), \(Z=\ell Y+v\). Denote the curvature numerator
by \(\mathcal K(X,Z)=\langle R(X,Z)Z,X\rangle_{g_t}\), with
\(R(X,Z)=[\nabla_X,\nabla_Z]-\nabla_{[X,Z]}\).
For constant coordinate vectors it equals
\begin{align*}
 &\partial_{XZ}g_t(X,Z)-\tfrac12\partial_{ZZ}g_t(X,X)
   -\tfrac12\partial_{XX}g_t(Z,Z)\\
 &\hspace{14mm}
  +|\nabla_XZ|^2-\langle\nabla_XX,\nabla_ZZ\rangle .
\end{align*}
With \(|v|\) measured by \(\gamma\), put
\(E=t\ell^2+t^2|\ell||v|+t^3|v|^2\).
Write \(\psi=1-t^2U/2\). The entries needed for the three
second derivative terms are
\[
 g_t(X,Z)=-h(B_s,v),\qquad
 g_t(X,X)=\psi j^2+h(B_s,B_s),\qquad
 g_t(Z,Z)=\ell^2\psi+h(v,v).
\]
Consequently the respective terms are
\[
 -t\ell Df,\qquad
 K\ell^2+\tfrac14 t^2\operatorname{Hess}_{\gamma}U(v,v),
 \qquad \tfrac14 t^2 D^2T,
\]
each up to \(O(E)\). Indeed, the only first derivative of
\(B_s\) that can contribute is \(\partial_q B_s\).
Thus \(\partial_q g_t(X,v)=-h(\mathcal F,v)\), and
\(\partial_{ZZ}h(B_s,B_s)=2\ell^2h(\mathcal F,\mathcal F)\).
The equality of the pure fiber second derivative of \(U\)
with its Hessian at the center uses the normal coordinates.
Every derivative of \(\psi\) carries a factor \(t^2\).

For the remaining terms the Koszul formula gives the three
components of the covector dual to \(2\nabla_XZ\) at the center
as
\[
 \big(\partial_Z\psi,\ 
       \ell\,\partial_s\psi+h(\mathcal F,v),\
       (\partial_s h)(v,\cdot)-\ell h(\mathcal F,\cdot)\big).
\]
The vertical component has size \(O(t^2|v|+t|\ell|)\), so
its squared norm costs \(O(E)\) after contraction by \(h^{-1}\).
The second component equals \(tf+O(t^2)(|\ell|+|v|)\).
Hence \(|\nabla_XZ|^2=t^2f^2/4+O(E)\).
The dual of \(\nabla_XX\) is \(O(t^2)\) in every component.
The dual of \(\nabla_ZZ\) is
\(O(t\ell^2+t|\ell||v|+t^2|v|^2)\), since all first
derivatives of \(h\) at the center are \(O(t^2)\).
Only vertical contraction costs \(O(t^{-1})\), so
\(\langle\nabla_XX,\nabla_ZZ\rangle=O(E)\).

Completing the square gives
\begin{align}
 \mathcal K(X,Z)
  ={}& K\left(\ell-\frac{t Df}{2K}\right)^2\notag\\
   &+\tfrac14t^2\left(f^2-\frac{(Df)^2}{K}
           +D^2T+\operatorname{Hess}_\gamma U(v,v)\right)+O(E).
 \label{mixedcompletion}
\end{align}
The estimates are uniform by compactness and smooth dependence
of the charts on their initial frames. In the variables
\((\ell,\widetilde v)=(\ell,tv)\) the two leading terms form
a quadratic form independent of \(t\). Indeed \(Df\) is linear
in \(v\), and the left side of \eqref{ineq} is quadratic in \(v\).
The form is positive for \(\widetilde v\ne0\) by \eqref{ineq}, while for
\(\widetilde v=0\) the first term is \(K\ell^2\).
Compactness on \(\ell^2+|\widetilde v|^2=1\) gives a uniform
positive minimum. Since \(E\le 2t(\ell^2+t^2|v|^2)\), we obtain
\begin{equation}\label{mix}
            \mathcal K(X,\ell Y+v)\ge c_0(\ell^2+t^2|v|^2)
\end{equation}
for a constant \(c_0>0\). This holds for any orthonormal
horizontal frame for the auxiliary metric \(g\oplus\gamma\),
by reversing the sign of \(\ell\) if necessary.

We give the estimates needed when both spanning vectors tilt.
Let \(\mathcal R(A\wedge B,C\wedge D)=\langle R(A,B)D,C\rangle\).
In auxiliary unit horizontal and vertical vectors the orders are
\begin{align*}
 \mathcal R(X\wedge Y,X\wedge Y)&=K+O(t),\\
 \mathcal R(HH,HV),\quad\mathcal R(HH,VV),\quad
       \mathcal R(HV,HV)&=O(t),\\
 \mathcal R(HV,VV)&=O(t^2),\\
 \mathcal R(VV,VV)&=t\mathcal R_\gamma+O(t^2).
\end{align*}
Here \(HH,HV,VV\) indicate the horizontal and vertical
types of the two arguments of each bivector. The first line
follows from \eqref{mixedcompletion} with \(\ell=1,v=0\).
All metric components with a vertical index are \(O(t)\)
with their derivatives, and so are vertical derivatives of
the horizontal components. Thus each first-kind Christoffel
symbol with a vertical index is \(O(t)\), and a contraction
in two vertical indices costs \(O(t^{-1})\). This proves the
second line. For the third line note that symbols with two
vertical and one horizontal index are \(O(t^2)\) at the
center. Indeed \(\partial_s h,\partial_q h=O(t^2)\), and
the mixed entries vanish on the entire central fiber.
In a vertical contraction with three free vertical indices
one symbol has two vertical and one horizontal index, the
other three vertical indices. In a horizontal contraction
one symbol again has two vertical and one horizontal index.
The second derivative terms contain either a horizontal
derivative of \(h\) or two vertical derivatives of a mixed
entry. These are \(O(t^2)\) and zero, respectively.
For four vertical indices the intrinsic curvature of
\(h=t(\gamma-tT/2)\) has the displayed leading term, and
the additional horizontal contractions are \(O(t^4)\).

If a plane contains a horizontal direction, \eqref{mix}
already applies. This also covers every plane if \(\dim F=1\).
Otherwise diagonalize the quadratic form given by the squared
norm of horizontal projection on the plane in an auxiliary
orthonormal basis. The two horizontal projections are orthogonal
and hence so are the two vertical projections. The basis takes
the form
\[
 x X+u V_1,\quad zY+v_0 V_2,\qquad
 x^2+u^2=z^2+v_0^2=1,\quad x\ge z\ge0,\quad 0\le u\le v_0,
\]
where each pair \(X,Y\) and \(V_1,V_2\) is orthonormal, with
arbitrary orthonormal completion if a projection is zero.
If \(v_0<1/2\), the curvature numerator is
\(Kx^2z^2+O(t)\), which is uniformly positive for small \(t\)
since \(x\ge z>\sqrt{3}/2\). Otherwise split the bivector into
\[
 xX\wedge(zY+v_0 V_2),\qquad uz V_1\wedge Y,\qquad
 u v_0 V_1\wedge V_2 .
\]
Put \(a_1=xz,\ a_2=txv_0,\ a_3=\sqrt t\,uv_0\).
By \eqref{mix} the first diagonal term is at least
\(c_0(a_1^2+a_2^2)\) and the second is nonnegative.
The third is at least \(\tfrac12(\min\sec_\gamma)a_3^2\)
for small \(t\). The absolute sum of the cross terms is at most
\[
 C\big(t xuz^2+t xuzv_0+t^2xuv_0^2+t^2u^2zv_0\big)
 \le C\big(3\sqrt t\,a_1a_3+\sqrt t\,a_2a_3+2t a_3^2\big),
\]
where \(z\le 2v_0\). This is at most
\(C'\sqrt t\,(a_1^2+a_2^2+a_3^2)\) and can be absorbed
uniformly. Since \(v_0\ge1/2\) and \(x^2+u^2=1\), the three
\(a_i\) cannot vanish simultaneously. This proves the proposition.
\end{proof}

\section{The base and the rotation action on the fiber}
\label{data}

\subsection{A moving direction on the base}

Write \(p\in S^2\subset\mathbb R^3\), let \(\Pi_p=I-pp^t\), and set
\[
 D_0=\operatorname{diag}(-1,0,1),\quad
 B_p=I-\rho\Pi_p D_0|_{p^\perp},\quad
 g_\rho(b,b)=|B_p^{-1}b|^2,\quad I_p b=p\times B_p^{-1}b .
\]
The eigenvalues of \(B_p\) on \(p^\perp\) lie in
\([1-\rho,1+\rho]\). Thus for \(0<\rho<1\) the map \(I_p\)
is an orientation-preserving isometry from \((T_pS^2,g_\rho)\)
to \(p^\perp\) with its Euclidean metric. Smooth dependence
on \(\rho\) and compactness give \(K=1+O(\rho)\) in each
fixed \(C^k\) norm, so \(K>0\) for small \(\rho\).
On a positive \(g_\rho\)-orthonormal frame \((b,w)\) put
\[
 N=I_p b,\qquad \nu=I_p w=p\times N .
\]
Then \(b=-B_p\nu,\ w=B_pN\), and \((N,\nu,p)\) is positively
oriented. Along the unit speed base geodesic, in fixed Euclidean
coordinates,
\begin{equation}\label{motion}
 \frac{dN}{dt_b}=\rho W(N),\qquad W(N)=(D_0N)\times N .
\end{equation}
Here \(t_b\) is base arclength. To check the formula write
\(C=-\rho D_0,\ l=B_p^{-1}b,\ \xi=B_p^{-1}l\). For the round
covariant derivative,
\[
 (\nabla^{\rm rd}_z B)v=-(p\cdot Cv)z-(z\cdot v)\Pi_p Cp.
\]
Differentiating \(|B_p^{-1}b|^2/2\) in a variation with field \(z\)
gives \(\langle\xi,\nabla^{\rm rd}_b z-(\nabla^{\rm rd}_z B)l\rangle\).
Integrating by parts for fields vanishing at the two ends
gives the Euler equation
\(\nabla^{\rm rd}_b\xi=(p\cdot Cl)\xi+(p\cdot C\xi)l\).
Since \(l=B_p\xi\) and \(b\cdot\xi=|l|^2=1\), it follows that
\[
 \nabla^{\rm rd}_b l=(\nabla^{\rm rd}_bB)\xi+B_p\nabla^{\rm rd}_b\xi
 =-\Pi_p Cp+(p\cdot Cl)l=-(p\cdot CN)N .
\]
In the oriented orthonormal frame \((p,l,N)\), this gives
\[
 \frac{d}{dt_b}(p\times l)
 =b\times l+p\times\nabla^{\rm rd}_b l
 =-(N\cdot Cl)p+(p\cdot CN)l=-(CN)\times N ,
\]
which is \eqref{motion}.

We will use a fixed vector \(e=(1,1,1)\) and the functions
\[
 \lambda=e\cdot N,\qquad \eta=e\cdot\nu,\qquad
 T_*(z)=(e\cdot z)^2-z_2^2/2 .
\]
Extend \(\lambda(z)=e\cdot z\) and \(W(z)=(D_0z)\times z\)
to \(\mathbb R^3\) and use \(W\phi=d\phi(W)\) for the
directional derivative. For \(N=(u,v,z)\) one has
\(W=(-vz,2uz,-uv)\). On the unit circle \(\lambda(N)=0\),
\begin{equation}\label{drift}
 W^2T_*=(W\lambda)^2+3v^4>0,\qquad
 W^2\lambda=3(u+z)(u^2+z^2).
\end{equation}
These follow by differentiating and substituting \(v=-u-z\).
If in addition \(v=0\), then \(W\lambda=2uz\ne0\).
In particular \(\lambda,W\lambda,W^2\lambda\) have no common
zero on the unit sphere. For small \(\sigma>0\) define
\begin{equation}\label{L}
 L=\lambda+\sigma^2 W^2\lambda,\qquad
 L_i=\sigma^i W^i L,\quad 0\le i\le 4,\qquad
 D_L=|L|+|L_1|+|L_2|.
\end{equation}
On \(S^2\) there is a constant \(b_0>0\), independent of
small \(\sigma\), such that
\[
 D_L\ge b_0\sigma^2,\qquad |L_3|+|L_4|\le C\sigma D_L .
\]
Indeed \(|L|+|WL|+|W^2L|\) converges uniformly to a
strictly positive function on \(S^2\). Multiplication by
\(\sigma^2\) gives the first bound, and the second follows
from the uniform boundedness of \(W^3L,W^4L\).
The polynomials \(L,L_2\) are odd because application of
the quadratic vector field \(W\) reverses parity.

\subsection{The projective plane and its quadratic moment}

Take \(F=\mathbb{CP}^2\) with the Fubini--Study metric \(\gamma\)
normalized by the Hopf submersion from the unit \(S^5\).
Its sectional curvature on an orthonormal pair \(v,w\) is
\(1+3\gamma(Jv,w)^2\), where \(J\) is the complex structure.
In particular it is strictly positive.
The group \(\mathrm{SO}(3)\) acts on \(\mathbb C^3\) by real
matrices, inducing isometries of \(F\). For \(k\in\mathbb R^3\)
the infinitesimal action is represented by \(J_k=k_\times\),
where \(k_\times l=k\times l\).

For \(A\in\mathfrak{su}(3)\), let \(A^\#\) be its infinitesimal
action on \(F\) and put
\[
 \mathfrak m_{y,v}(A)=\gamma(A^\#(y),v)
                    =\operatorname{Re}(\tilde v^*Az),
\]
where \(z\) is a unit lift of \(y\) and \(\tilde v\) is the
horizontal lift of \(v\). We omit the subscripts when the flag
is understood. Use the harmonic quadratic polynomial
\begin{equation}\label{quad}
 \mathcal P(l)=i(ll^t-|l|^2 I/3)\in\mathfrak{su}(3),
                  \qquad l\in\mathbb R^3 .
\end{equation}
It satisfies \(\mathcal P(Rl)=R\mathcal P(l)R^{-1}\) for
\(R\in\mathrm{SO}(3)\).
Put
\begin{equation}\label{derivs}
 \begin{gathered}
 H=J_p,\quad X=J_N,\quad Y=J_\nu,\qquad
 m\cdot k=\mathfrak m(J_k),\\
 \mathcal P=\mathcal P(p),\qquad
 \mathcal V=\partial_N\mathcal P(p),\qquad
 \mathcal U=\partial_\nu\mathcal P(p).
 \end{gathered}
\end{equation}
The square brackets with two arguments below are matrix
commutators. Equivariance gives
\([J_k,\mathcal P(l)]=\partial_{k\times l}\mathcal P(l)\).
In particular
\begin{align}
 [H,\mathcal V]&=\mathcal U,\qquad
 [Y,\mathcal P]=\mathcal V,\qquad [X,\mathcal P]=-\mathcal U,\notag\\
 [X,\mathcal U]+[\mathcal V,Y]&=6\mathcal P .
 \label{comm}
\end{align}
Indeed the left side of the last identity is
\(4\mathcal P-\partial^2_{\nu\nu}\mathcal P-\partial^2_{NN}\mathcal P\).
Harmonicity turns the last two terms into
\(\partial^2_{pp}\mathcal P(p)=2\mathcal P\).

\begin{lemma}\label{normal}
The regular part of \(F\) has a smooth orbit coordinate
\(r\in(0,r_*)\), where \(r_*=\pi/4\), given by arclength on
perpendicular geodesics. The sets \(r=0,r_*\) are the two
singular orbits. On the regular part \(m=0\) is equivalent to
\(v=M_0\partial_r\), where \(M_0=\gamma(v,\partial_r)\).
There is a locally smooth orthonormal frame \(e_1,e_2,e_3\)
determined by \(y\) up to simultaneous reversal of \(e_1,e_2\),
in which
\begin{equation}\label{product}
 \mathfrak m(\mathcal P(l))=M_0 P_0(l),\qquad
 P_0(l)=(e_1\cdot l)(e_2\cdot l),\qquad M_0^2=|v|^2
 \quad(m=0).
\end{equation}
The polynomial \(P_0\) is independent of the choice of frame,
and \(M_0\) is defined linearly on all regular tangent spaces.
All these data are equivariant under rotations.
Near either singular orbit the distance to that orbit equals
\(r\) or \(r_*-r\) respectively, and every \(v\) with \(m=0\)
there is normal to the orbit.
\end{lemma}

\begin{proof}
Choose the phase of a unit representative \(z\) of \(y\)
so that its complex bilinear square \(z^t z\) is nonnegative real.
Writing \(z=a+ib\) with \(a,b\in\mathbb R^3\), this says that
\(a\perp b\) and \(|a|\ge|b|\). When \(0<|z^tz|<1\), the
representative is unique up to sign. Write
\[
 |a|=\cos r,\qquad |b|=\sin r,\qquad
 e_1=a/|a|,\quad e_2=b/|b|,\quad e_3=e_1\times e_2 .
\]
Thus \(\cos(2r)=|z^tz|\). The point and the lift of its radial
velocity are
\[
 z=\cos r\,e_1+i\sin r\,e_2,\qquad
 \tilde v_r=-\sin r\,e_1+i\cos r\,e_2,\qquad
                  0<r<r_*=\pi/4 .
\]
Indeed \(z^*\tilde v_r=0\) and \(|\tilde v_r|=1\), so this
great circle is horizontal for the Hopf submersion and projects
to a unit speed geodesic. Its velocity pairs to zero with
\(k_\times z\) in the real metric since the two diagonal
pairings \(e_i\cdot(k\times e_i)\) vanish.
The value of \(r\) is smooth on the regular part and determines
the orbit since any two oriented orthonormal frames are related by
a rotation. A rotation fixing the projective point there must
send \(z\) to \(z\) or \(-z\) by the phase normalization.
It therefore fixes \(e_3\) and either fixes or simultaneously
reverses \(e_1,e_2\). The stabilizer is finite, so the orbit
has dimension three and \(\partial_r\) spans its normal space.
For \(v=M_0\partial_r\)
we find
\[
 \operatorname{Re}\big(M_0\tilde v_r^* i(ll^t-|l|^2 I/3)z\big)
      =M_0(e_1\cdot l)(e_2\cdot l).
\]
Simultaneous reversal leaves \(P_0\) unchanged. Since the
phase can be chosen smoothly on a neighborhood of each regular
point, \(P_0\) is smooth there. The two end orbits are the
real projective plane and the smooth conic \(z^tz=0\),
respectively. Rotations are transitive on each by the same
real frame description. Both have real dimension two.

At every point, \(m=0\) means precisely that \(v\) is orthogonal
to the rotation orbit. The regular normal geodesics extend
perpendicularly to the two smooth compact end orbits by continuity
of the pairings with the rotation fields. The tubular neighborhood
theorem then gives the distance assertion, since nearby regular
points lie on these short normal segments.
\end{proof}

\section{The connection and the limiting inequality}\label{limit}

\subsection{Choice of parameters}

Choose a small \(\sigma>0\), then a small \(c>0\) and put
\begin{equation}\label{scales}
 \rho=c\sigma,\qquad \epsilon=1/100,\qquad
 s=c^{2+\epsilon},\quad \mu=c^{4-\epsilon},\quad
 \omega=c^{4-\epsilon/2}.
\end{equation}
Here \(s\) is a scalar parameter, unrelated to the local
coordinates in Section~\ref{criterion}. After fixing these
parameters and the corrections described below, we will choose
\(h>0\) small and finally \(\delta>0\) small. The scale \(t\)
of \eqref{metric} is chosen last.

Split the trivial three-plane bundle as
\(\mathbb Rp\oplus p^\perp\). Take the connection which makes
\(p\) parallel and transports \(p^\perp\) by the Levi-Civita
connection of \(g_\rho\) via \(I_p\). For the curvature
convention in Section~\ref{criterion},
\(R^g(b,w)b=-Kw\) and \(R^g(b,w)w=Kb\).
Thus the induced curvature annihilates \(p\), sends \(N\)
to \(-K\nu\) and \(\nu\) to \(KN\), and so equals \(-Kp_\times\).
Let \(\nabla^0\) be the induced unitary connection on the
complexification. Define the one-form \(\zeta\) and the
function \(\beta\) by
\[
 \zeta(b)=e\cdot I_p b,\qquad \beta=d\zeta(b,w).
\]
The isometric connection on the fiber is induced by
\begin{equation}\label{conn}
 \nabla_b=\nabla^0_b+c X+hc\lambda H+
             \delta c\big(\mathcal V/6-s\lambda\mathcal P\big).
\end{equation}
Every added term is linear in \(b\). On \(w\) substitute
\((\nu,-N)\) for \((N,\nu)\). In particular the two
coefficients of \(\delta c\) are
\[
 Q_b=\mathcal V/6-s\lambda\mathcal P,\qquad
 Q_w=\mathcal U/6-s\eta\mathcal P .
\]
In a local trivialization a connection \(d+\mathcal A\) has
horizontal lift \((b,-\mathcal A(b)z)\) on the vector bundle.
Taking the negative vertical bracket gives the action of
\(d\mathcal A(b,w)+[\mathcal A(b),\mathcal A(w)]\),
also after projectivization. The vector \(p\) and the maps
\(b\mapsto I_p b\), \(b\mapsto X\), \(b\mapsto\mathcal V\)
are parallel for the background connections, as is \(\mathcal P(p)\).
Thus the exterior derivative of the added one-form, taken
covariantly, is \(hc\beta H-s\delta c\beta\mathcal P\).
Before taking the infinitesimal action the curvature is
\begin{align}
 \mathcal F={}&-(K-c^2)H+hc\beta H-hc^2(\lambda X+\eta Y)
 -s\delta c\beta\mathcal P\notag\\
 &+\delta c^2(\mathcal P+s\lambda\mathcal V+s\eta\mathcal U)
           +c^2\delta\big(hE_1+\delta E_2\big),
 \label{curv}
\end{align}
where
\[
 E_1=\lambda[H,Q_w]+\eta[Q_b,H],\qquad E_2=[Q_b,Q_w].
\]
Indeed \([X,Y]=H\), \([X,H]=-Y\), \([H,Y]=-X\), and
\eqref{comm} gives
\([X,Q_w]+[Q_b,Y]=\mathcal P+s\lambda\mathcal V+s\eta\mathcal U\).
This exact expansion will allow us to divide by \(\delta\)
before passing to the limit.

\subsection{Rescaled variables}

Use the rescaled time \(\tau=c\,t_b\) and let a prime denote
\(d/d\tau=c^{-1}D\). In particular \(N'=\sigma W(N)\)
in fixed spatial coordinates by \eqref{motion}. Define
\begin{gather}
 x=\frac{m\cdot p}{\delta},\quad y_1=\frac{m\cdot\nu}{\delta},
 \quad a=\frac{h\,m\cdot N}{\delta},\quad
 Z=\frac{h\Pi_p m}{\delta}=aN+h y_1\nu,\quad A=e\cdot Z,\label{mom}\\
 P=\mathfrak m(\mathcal P),\quad V=\mathfrak m(\mathcal V),\quad
 U_1=\mathfrak m(\mathcal U),
 \qquad
 \widehat R=P+s(\lambda V+\eta U_1)-A .
 \label{Rhat}
\end{gather}
It is essential that \(x,Z,A,\widehat R\) are independent of
the direction \(b\) for fixed \(p,y,v\).
In fact \(\lambda V+\eta U_1=\mathfrak m(\partial_{\Pi_p e}\mathcal P(p))\).
All of them are linear in \(v\).

We seek a vertical correction and a horizontal change of the form
\begin{equation}\label{prescription}
 T=\frac{\delta^2}{c^2}\mathcal T,\qquad U=\delta^2 H_0(r),
\end{equation}
where \(\mathcal T\) will be a smooth quadratic expression
in the allowed linear variables and \(v\). By homogeneity we
may impose
\begin{equation}\label{norm}
                  |v|^2+x^2+y_1^2+a^2=1 .
\end{equation}
For fixed \(c,h\) take the limit \(\delta\downarrow0\), and
then \(h\downarrow0\). In the first limit \(m\to0\), since
its components are \(\delta x,\delta y_1,\delta a/h\).
In the second \(Z=aN,\ A=a\lambda\).
We allow \(x,y_1,a\) to vary freely in the limiting problem
subject to \eqref{norm}. This enlarges the set of possible limits.

Here are the limiting equations. Write \(B=A'\), \(C_A=A''\),
and define \(R=P+s\lambda V-A\). Then
\begin{align}
 a'&=0,\qquad U_1=-P',\qquad
 x'=-y_1-U_1/6,\qquad x''=-x-R,\label{dyn}\\
 \widehat R&=R-s\eta P',\qquad
 f/\delta\ \longrightarrow\
 F_0=-(K-c^2)x+c^2\widehat R-sc\beta P .
 \label{dynF}
\end{align}
The transport of \(y,v\) in the limit is by rotations for
\(\nabla^0+cX\), so \(r'=0\). In a frame \(e_i\) of
Lemma~\ref{normal} transported with \(y\), the components of
the vectors satisfy
\begin{equation}\label{rot}
 p'=u=-\nu,\qquad u'=-p,\qquad N'=0,\qquad M_0'=0 .
\end{equation}
The equation for \(N\) in \eqref{rot} refers to its components
in the transported frame. The equation \(N'=\sigma W(N)\)
refers to the fixed Euclidean coordinates. The functions
\(\lambda,\eta,L\) always use the fixed coordinates.

To check the transport equations use a \(\nabla^0\)-parallel
frame along the geodesic, in which \(p,N,\nu\) are constant.
Set \(D_1=X+h\lambda H+\delta Q_b\). A unit lift \(z\) of
the fiber point and the corresponding horizontal lift
\(\tilde v\) of the fiber vector satisfy \(z'=-D_1z\) and
\(\tilde v'=-D_1\tilde v\), because the parallel maps are
unitary. For a constant skew-Hermitian matrix \(L_0\) in this
frame, differentiating \(\operatorname{Re}(\tilde v^*L_0z)\)
therefore gives
\[
 \mathfrak m(L_0)'=\mathfrak m([D_1,L_0]).
\]
Applying this identity to \(H,Y,X\), respectively, gives
the following exact equations before taking limits.
\begin{align*}
 x'&=-y_1-U_1/6,\\
 y_1'&=x-\lambda a+\mathfrak m([\mathcal V,Y])/6+s\lambda V,\\
 a'&=h^2\lambda y_1+
             h\mathfrak m([\mathcal V/6-s\lambda\mathcal P,X]) .
\end{align*}
For example, \([Q_b,H]=-\mathcal U/6\), so no term
involving \(\lambda\) occurs in \(x'\). At \(h=\delta=0\)
we obtain \(P'=-U_1\) and \(U_1'=\mathfrak m([X,\mathcal U])\).
Consequently
\[
 x''=-y_1'-U_1'/6
 =-x+\lambda a-s\lambda V
       -\tfrac16\mathfrak m([\mathcal V,Y]+[X,\mathcal U])
 =-x-R .
\]
The limiting transport is a rotation with infinitesimal
generator \(-X\) in the parallel frame. The components of
a parallel vector in the transported frame consequently
differentiate by \(X\). Since \(Xp=-\nu,\ X\nu=p\) and
\(XN=0\), this gives \eqref{rot}. The rotation preserves the
orbits, the normal coordinate \(r\) and the radial component
of \(v\). In particular the derivatives of \eqref{product}
on a regular orbit can be computed using \eqref{rot}.

For the curvature itself, \eqref{curv} gives the exact formula
\[
 \frac f\delta=-(K-c^2)x+hc\beta x+c^2\widehat R-sc\beta P
        +c^2\mathfrak m(hE_1+\delta E_2).
\]
Here the term \(-hc^2(\lambda X+\eta Y)\) in \eqref{curv}
has become \(-c^2 A\) in \(c^2\widehat R\).
Together with the equations for \(x,y_1,a,z,\tilde v\)
and \(Z=aN+h y_1\nu\), this gives a smooth system in the
enlarged variables through \(h=\delta=0\), for fixed \(c,\sigma\).
The same conclusion holds for the derivatives obtained by
applying this system to smooth functions of these variables.
In particular no estimate on \(a/h\) is needed to differentiate
the rescaled curvature or the corrections.

Since \(D=c\,d/d\tau\), we have
\(\delta^{-2}D^2T=\mathcal T''\) and
\(\delta^{-1}Df=c(f/\delta)'\). Dividing \eqref{ineq}
by \(\delta^2\) therefore gives the limiting problem
\begin{equation}\label{goal}
 F_0^2-\frac{c^2}{K}(F_0')^2+
               \mathcal T''+\operatorname{Hess}_{\gamma}H_0(v,v)>0
 \quad\text{on \eqref{norm} with } m=0.
\end{equation}
When \(r\) is regular, the last term is
\(\frac{d^2H_0}{dr^2}|v|^2\), since \(v\) is radial and
\(\partial_r\) is a unit geodesic field. We will choose
\(H_0\) with a smooth even extension at each endpoint, so
the same formula will hold on the normal spaces there.

\subsection{An initial estimate}

Start with the potential
\begin{equation}\label{initial}
            \mathcal T_0=5c^2 x^2-\mu x\widehat R .
\end{equation}
Write \(S_0=F_0^2-c^2(F_0')^2/K+\mathcal T_0''\).
There are constants \(b_1>0\) and \(C_0<\infty\) such that
\begin{align}
 S_0\ \ge\ &b_1\big(x^2+c^2(x')^2+\mu R^2\big)\notag\\
 &-C_0\omega c^{2-3\epsilon/2}
       \big((P')^2+a^2+s^2|v|^2\big)
       -C_0\omega c^{4-3\epsilon/2}(P'')^2 .
 \label{initialbound}
\end{align}
This estimate holds also on the singular orbits. All constants
in the verification below are uniform on the limiting flags,
for \(c\) small and \(0<\sigma\le1\).

Put \(D_2=|P'|+|a|+s|v|\). The pairings \(P,V\) and their
first three derivatives are \(O(|v|)\), since their derivatives
are given by repeated commutation with \(X\). No choice of
orbit frame is needed for these bounds. In spatial coordinates
\[
 |\lambda'|\le C\sigma,\quad |\lambda''|\le C\sigma^2,\quad
 |\eta'|\le C/c,\quad |\eta''|\le C/c^2 .
\]
The first two follow from \eqref{motion}. For the others use
\(\nu=p\times N\) and the uniform bounds on the base geodesic
equation in ordinary arclength. Also \(K'=O(\rho/c)=O(1)\)
and \(\beta=O(1),\ \beta'=O(c^{-1})\), by smooth dependence
on \(\rho\). In particular \(B=a\lambda'\) and \(C_A=a\lambda''\).
The product rule gives
\begin{align*}
 |P|&\le |R|+C D_2,\quad |\widehat R-R|\le Cs|P'|,\qquad
 |\widehat R'|\le C D_2,\quad
 |\widehat R''|\le C(D_2+|P''|),\\
 |F_0+(K-c^2)x|&\le C(c^2|R|+scD_2),\\
 |F_0'+(K-c^2)x'|&\le C(|x|+s|R|+c^2D_2).
\end{align*}
For example, the terms with derivatives of \(\eta\) in
\(\widehat R''-R''\) are bounded by
\(C((s/c^2)|P'|+(s/c)|P''|)\). Both prefactors are bounded.
For the last line use
\[
 F_0'+(K-c^2)x'=-K'x+c^2\widehat R'
                      -sc(\beta'P+\beta P')
\]
and \(s\le c^2\). The inequalities
\((a+b)^2\ge a^2/2-b^2\) and \((a+b)^2\le 2a^2+2b^2\),
applied to the positive and negative squares respectively,
now give the lower bound
\[
 \tfrac13 x^2-3c^2(x')^2-C(c^4 R^2+c^6 D_2^2)
\]
for small \(c\). The first term of \(\mathcal T_0\) contributes
\(10c^2((x')^2-x^2-xR)\). For the second use
\[
 -(x\widehat R)''=(x+R)\widehat R-2x'\widehat R'-x\widehat R''.
\]
In this identity \(R\widehat R\ge R^2/2-Cs^2(P')^2\).
For the other products Young's inequality gives
\begin{align*}
 10c^2|xR|+\mu|x|(|\widehat R|+|\widehat R''|)
 &\le \tfrac18 x^2+C(c^4+\mu^2)R^2
       +C\mu^2\big(D_2^2+(P'')^2\big),\\
 2\mu |x'\widehat R'|
 &\le c^2(x')^2+C\mu^2 c^{-2}D_2^2 .
\end{align*}
Thus a fixed positive multiple of \(x^2+c^2(x')^2\)
remains for small \(c\). The total cost against \(R^2\)
is \(O(c^4+\mu^2)=o(\mu)\). Finally
\[
 c^6+\mu s^2=O(\mu^2/c^2),\qquad
 \mu^2/c^2=\omega c^{2-3\epsilon/2},\qquad
 \mu^2=\omega c^{4-3\epsilon/2}.
\]
Substituting \(D_2^2\le3((P')^2+a^2+s^2|v|^2)\) proves
\eqref{initialbound}.

\section{The estimate on regular orbits}\label{regular}

We work on \(m=0\) and first suppose \(r\) is regular.
Write \(p_i=e_i\cdot p\), \(u_i=e_i\cdot u\) in the frame of
Lemma~\ref{normal} and use \eqref{rot} to differentiate these
components. Put
\[
 P_0=P_0(p)=p_1p_2,\qquad
 G=|\nabla_{\mathbb R^3}P_0(p)|^2=p_1^2+p_2^2,\qquad
 n_*=\frac{\Pi_p\nabla_{\mathbb R^3}P_0(p)}{\sqrt G}\quad(G>0).
\]
Here \(P_0(l)\) is the polynomial in \eqref{product}. Thus
\(0\le G\le1,\ |n_*|\le1\) and \(P=M_0 P_0\).
Use the fixed spatial components of \(n_*\) in \eqref{L}.
Define
\[
 Y_0=s M_0\sqrt G\, L(n_*),\qquad
 \chi_*=\chi(\lambda(n_*)).
\]
Here \(\chi\) is a smooth even function with values in \([0,1]\)
equal to one on \([-r_0,r_0]\) and zero outside
\((-2r_0,2r_0)\). The positive constant \(r_0\) will be small.
Choose also a smooth function \(0\le\theta\le1\) on the real line
equal to zero on \((-\infty,1]\) and one on \([2,\infty)\).
Write \(\Theta=\theta(G/c)\). We extend each expression
containing \(n_*\) and multiplied by \(\Theta\) by zero at \(G=0\).

Fix
\[
 \alpha=\frac12,\qquad \gamma_0=-\frac1{42},\qquad
 d_0=\frac{19}{1000}.
\]
For positive constants to be chosen in the proof, set
\begin{align}
 T_{\rm reg}={}&\tfrac{\Lambda}{2}G\widehat R^2+
      G^3(-A+\alpha\Theta Y_0)\widehat R
      +k_1 GA^2+k_2\sigma^{-2}T_*(Z)\notag\\
 &+\Theta(1-\chi_*)G^3(\gamma_0 A Y_0+\tfrac{d_0}{2}Y_0^2)
       +\kappa s^2 M_0^2(G+c)^{3/5}\notag\\
 &+\Theta s^2 M_0^2\left(\tfrac{d_1}{2}G^5 L(n_*)^2
                         +d_2 G^6 L(n_*)L_2(n_*)\right).
 \label{regularT}
\end{align}
The cutoff \(\Theta\) occurs once in each term involving
\(n_*\). In particular \(-G^3A\widehat R\) has no cutoff.
For every fixed \(c>0\) the terms containing \(n_*\) vanish
on the neighborhood \(G<c\) of its undefined set.
Simultaneous reversal of \(e_1,e_2\) leaves \(P_0\), its
gradient and \(n_*\) unchanged. Hence \eqref{regularT} is
smooth on the regular part. We use it also for flags with
\(m\ne0\), taking \(M_0=\gamma(v,\partial_r)\) there and
using the original \eqref{mom}--\eqref{Rhat}. Each term
is quadratic in \(v\). Although we use the moving frame to
differentiate, \(P_0\) is defined by \(y\), and \(n_*\) by
\(p,y\). These and the direction-independent quantities
\(Z,A,\widehat R\) do not require a choice of \(b\).

\begin{lemma}\label{reglemma}
There are choices of \(k_1,k_2,r_0,d_1,d_2>0\) and of the
cutoffs above such that for every sufficiently small fixed
\(\sigma>0\) one can choose \(\kappa,\Lambda>0\) so that
for all sufficiently small \(c>0\),
\[
                       S_0+\omega T_{\rm reg}''>0
\]
on the regular limiting flags satisfying \eqref{norm}.
For each fixed choice of these parameters, including \(c\),
the positive lower bound is uniform up to both singular orbits.
\end{lemma}

\begin{proof}
Only the monomial in \eqref{product}, the rotation law
\eqref{rot} and the spatial motion \eqref{motion} enter the
estimates. We allow the orthonormal frame of
Lemma~\ref{normal} to range over all oriented frames, including
all limiting frames at either end. On this enlarged set
\(|M_0|=|v|\). We first isolate the directions where the
squares in \eqref{initialbound} do not themselves give a
strict estimate, then choose the coefficients in
\eqref{regularT} on those directions.

\paragraph{Estimates for the monomial.}
Uniformly for \(|p|=|u|=1,\ u\perp p\), we have
\begin{align}
 |G'|&\le C\sqrt G,\quad |G''|\le C,\quad |P'|\le |M_0|\sqrt G,
 \notag\\
 G |P''|&\le C(|P|+\sqrt G |P'|).
 \label{monomial}
\end{align}
For the last inequality suppose, by symmetry, that
\(|p_2|\le |p_1|\). Since \(P_0'=u_1p_2+p_1u_2\), we have
\[
 |p_1u_2|\le |P_0'|+|p_2|,
 \qquad P_0''=-2P_0+2u_1u_2.
\]
Using \(G\le 2p_1^2\) gives
\(G|u_1u_2|\le 2\sqrt G\,|P_0'|+2|P_0|\).
Multiplying by \(|M_0|\) proves \eqref{monomial}.
Also \(P_0^{(3)}=-4P_0'\), so away from \(G=0\) the sum
\(|P_0''|+|P_0^{(3)}|\) is bounded by a constant times
\(|P_0|+|P_0'|\). As \(G\to0\),
\begin{equation}\label{atpole}
 G''=2(u_1^2+u_2^2-G)\longrightarrow 2,\qquad
 (G')^2\le4G .
\end{equation}
Indeed \(p_3^2+u_3^2\le1\), so \(u_3^2\le G\) and
\(2-4G\le G''\le2\). The bound on \(G'\) follows by
Cauchy--Schwarz.

\paragraph{Normalization.}
Put
\begin{equation}\label{normD}
 D_*^2=P^2+G(P')^2+a^2+s^2 M_0^2(G+c)^{-2/5}.
\end{equation}
If \(D_*=0\), then \(M_0=a=0\). Thus \(v=0\),
\(T_{\rm reg}''=0\) and \(x'=-y_1\), so
\eqref{initialbound} is strictly positive by \eqref{norm}.
Assume henceforth that \(D_*>0\).
We show that the negative terms in \eqref{initialbound}
are \(o(\omega D_*^2)\) uniformly as \(c\downarrow0\).
The terms with \(a^2+s^2|v|^2\) have this property directly
by \eqref{normD}, since \(G+c\le2\).
For \(G\ge c^{9/5}\) the ratio
\(c^{2-3\epsilon/2}(P')^2/D_*^2\) is at most
\(c^{1/5-3\epsilon/2}\). On the complement it is bounded by
\[
 c^{2-3\epsilon/2}G(G+c)^{2/5}/s^2
                \le C c^{1/5-7\epsilon/2}.
\]
For \(G\ge c\) use the last inequality in \eqref{monomial}
to bound the ratio \(c^{4-3\epsilon/2}(P'')^2/D_*^2\)
by \(C c^{2-3\epsilon/2}\). For \(G<c\), use
\(|P''|\le C|M_0|\) to bound it by
\(C c^{2/5-7\epsilon/2}\). These exponents are positive.

For \(G>0\) use the pointwise quantity
\(\|E\|_G=|E|+\sqrt G|E'|+G|E''|\), for scalars or vectors.
Products satisfy \(\|EF\|_G\le2\|E\|_G\|F\|_G\).
By \eqref{monomial}, \(\|G^\tau\|_G\le C_\tau G^\tau\)
for fixed real \(\tau\), and \(\|\theta(G/c)\|_G\le C\).
The latter estimate follows because the first two derivatives
of \(\theta(G/c)\) vanish outside \(c\le G\le2c\), where
\(1/c\le 2/G\). We claim
\begin{align}
 \|R\|_G+\|\widehat R\|_G&\le C D_*,\qquad
         \|\widehat R-R\|_G=o(D_*),\label{weights}\\
 s|M_0|\sqrt G\,\|\varphi(n_*)\|_G
 &\le C_\varphi\big(s|M_0|\sqrt G+(s/c^2)D_*\big)
 \label{weightsn}
\end{align}
for any fixed smooth function \(\varphi\) on the closed unit ball.
First, \(\|P\|_G\le CD_*\) by \eqref{monomial}. The other
terms of \(R\) have weighted norm at most
\(C(|a|+s|M_0|)\le CD_*\), since only the slow spatial
coordinate \(\lambda\) occurs and \(V=M_0\partial_N P_0(p)\).
For \(\widehat R-R=-s\eta P'\), the terms in which \(\eta\)
is differentiated are bounded by
\[
 C\left(\frac{s}{c}\big(\sqrt G|P'|+G|P''|\big)
              +\frac{s}{c^2}G|P'|\right)
 \le C\frac{s}{c^2}D_*=o(D_*).
\]
The remaining terms are bounded by
\(Cs(|P'|+\sqrt G|P''|+G|P'''|)\).
If \(G\to0\), division by \(D_*\) bounds this by
\(C\sqrt G(G+c)^{1/5}\), using \eqref{normD} and
\(|P''|+|P'''|\le C|M_0|\). If \(G\) stays bounded below,
\eqref{monomial} and \(P'''=-4P'\) instead give \(O(s)\)
after division. Every sequence has a subsequence of one of
these types, proving \eqref{weights} uniformly.

For \eqref{weightsn} write
\[
                 n_*=(V_*N-P_0'\nu)/\sqrt G,\qquad
                 V_*=\partial_N P_0(p).
\]
This follows by resolving the projected gradient in the
basis \(N,\nu\) and using \(u=-\nu\).
The two coefficients have bounded \(\|\cdot\|_G\) norm.
In fact \(|V_*|,|P_0'|\le\sqrt G\), their first two derivatives
are bounded by \eqref{rot}, and
\(\|G^{-1/2}\|_G\le CG^{-1/2}\). In spatial coordinates
\(N',N''\) are bounded, whereas differentiating \(\nu\)
contributes at most
\[
 C\left(\frac{|P_0'|}{c}
        +\frac{\sqrt G|P_0''|}{c}
        +\frac{\sqrt G|P_0'|}{c^2}\right)
\]
to \(\|n_*\|_G\). Here differentiating \(G^{-1/2}\)
in the term with \(\nu'\) adds at most \(C|P_0'|/c\).
The chain rule for \(\varphi(n_*)\) also produces a term
bounded by \(C_\varphi G|n_*'|^2\). This is at most
\(C_\varphi(1+|P_0'|^2/c^2)\), and
\(|P_0'|^2\le\sqrt G|P_0'|\).
Multiplying the preceding bounds by \(s|M_0|\sqrt G\)
and using
\(\sqrt G|P'|+G|P''|\le CD_*\) proves \eqref{weightsn}.
The strict inequality \(s=o(c^2)\) makes its last term
negligible compared with \(D_*\).

These estimates bound the second derivative of every term
in \eqref{regularT} by \(CD_*^2\) for fixed \(\sigma\) and
fixed coefficients. More explicitly, for \(G>0\) the loss
from taking two derivatives is at most \(G^{-1}\) in this norm.
The terms containing \(G\widehat R^2\) or \(GA^2\) have
weighted norm \(O(GD_*^2)\), and the terms with \(G^3\)
have norm \(O(G^3D_*^2)\). For the latter, use
\(\|Y_0\|_G\le CD_*\) and apply \eqref{weightsn} directly
to the smooth functions \((1-\chi(\lambda))L\) or
\((1-\chi(\lambda))L^2\) when a cutoff is present.
For the terms with \(d_1,d_2\) factor out
\(G^4(sM_0\sqrt G)^2\) and \(G^5(sM_0\sqrt G)^2\),
respectively, and use \eqref{weightsn} on \(L^2,LL_2\).
Thus all terms with \(G^3\) or higher powers have second
derivative \(O(G^2 D_*^2)\).
Also \(\sigma^{-2}(T_*(Z))''=a^2 W^2T_*(N)\) in the limit.
For the term with \(\kappa\), use
\begin{equation}\label{radial}
 ((G+c)^{3/5})''=\tfrac35(G+c)^{-2/5}
            \left(G''-\tfrac25\frac{(G')^2}{G+c}\right).
\end{equation}
The parenthesis is bounded, and it is at least
\(2-4G-8/5\ge 1/5\) for \(0\le G\le1/20\).
Thus this term also has second derivative \(O(D_*^2)\),
with a positive coefficient near \(G=0\).
Bounds on second derivatives of the smooth terms extend to
\(G=0\) by continuity for fixed \(c\), with the same constants.

\paragraph{Reduction to two equalities in the limit.}
Fix \(\sigma>0\) for the limit \(c\downarrow0\). We divide
linear quantities by \(D_*\) and quadratic quantities by \(D_*^2\).
In particular all derivatives are taken \emph{before} division,
so \(D_*\) is a constant in the differentiation at the given
point. By \eqref{initialbound} and the preceding estimates,
\[
 \frac{S_0+\omega T_{\rm reg}''}{\omega D_*^2}
 \ \ge\ b_1\frac{\mu}{\omega}\frac{R^2}{D_*^2}
      +\frac{T_{\rm reg}''}{D_*^2}-o(1).
\]
For any fixed coefficients the second term is bounded.
Since \(\mu/\omega=c^{-\epsilon/2}\to\infty\), any sequence
of nonpositive left sides must have \(R/D_*\to0\).

Here is the precise compactness argument for choosing the
coefficients. Take the joint limits, along sequences with
\(c\downarrow0\), of the frame data, of \(G,G',G''\), of
\[
 \frac{P}{D_*},\quad\frac{\sqrt G P'}{D_*},\quad
 \frac{a}{D_*},\quad\frac{s M_0(G+c)^{-1/5}}{D_*},\quad
 \frac{R}{D_*},\quad\frac{\sqrt G R'}{D_*},
\]
and of the second derivative of each summand of
\eqref{regularT} divided by \(D_*^2\), with its constant
coefficient factored out. These coordinates are bounded.
Their set of limits is compact, being the intersection of
the nested compact closures obtained by requiring
\(0<c<1/j\), \(j=1,2,\ldots\), starting with \(j\) large.
We may pass to further subsequences whenever needed.

On the closed subset where \(R/D_*\to0\), the coefficient of
\(\Lambda\) is nonnegative. Indeed,
\[
 \tfrac12(G\widehat R^2)''
  =G(\widehat R')^2+G\widehat R\widehat R''
       +2G'\widehat R\widehat R'+\tfrac12G''\widehat R^2 .
\]
After division, the last three terms tend to zero by
\eqref{monomial} and \eqref{weights}, and the first has the
same limit as \(G(R')^2/D_*^2\).
It remains to make the other terms strictly positive where
\begin{equation}\label{contact}
                  R/D_*\to0,\qquad \sqrt G R'/D_*\to0 .
\end{equation}
We will then choose \(\Lambda\) large. Indeed, on a compact
space, if \(f,g\) are continuous, \(f\ge0\), and \(g>0\)
where \(f=0\), then \(Lf+g>0\) for all sufficiently large
\(L\). On the closed set \(g\le0\), if nonempty, \(f\)
has a positive minimum. We use this observation on the space
of limits, where the normalized coefficients are coordinate
functions.

\paragraph{Limits with \(G\to0\).}
Assume \eqref{contact}. All terms of order \(G^3\) or higher
in \eqref{regularT} contribute zero in the normalized limit
by the weighted estimates. Since \(G'\to0,\ G''\to2\) and
\[
 (GA^2)''=G''A^2+4G'AB+2G(B^2+AC_A),
\]
the two angular terms together contribute the limit of
\[
       \big(2 k_1\lambda^2+k_2 W^2T_*(N)\big)a^2/D_*^2 .
\]
For \(k_1>0\), a sufficiently small \(k_2>0\) makes this
coefficient positive on the whole sphere by \eqref{drift}
and compactness. Also \(s|M_0|/D_*\le(G+c)^{1/5}\to0\).
Thus \((P-A)/D_*\to0\) and \(\sqrt G P'/D_*\to0\) by
\eqref{contact}, since \(|(s\lambda V)'|\le Cs|M_0|\)
and \(|B|\le C\sigma|a|\). By \eqref{normD},
\[
 1=(1+\lambda^2)\frac{a^2}{D_*^2}
    +\frac{s^2M_0^2(G+c)^{-2/5}}{D_*^2}+o(1).
\]
The angular terms control the first summand and
\eqref{radial} with any fixed \(\kappa>0\) controls the
second, so the limiting sum is positive.

\paragraph{Positive limit of \(G\), with \(s|M_0|/D_*\to0\).}
For now omit \(\kappa\). The terms involving \(n_*\) disappear
by \eqref{weightsn}. We have \(P=A+o(D_*)\) and
\(P'=B+o(D_*)\). From \(P=M_0p_1p_2\) and \eqref{rot},
\[
 (P')^2-PP''-2P^2=M_0^2(u_1^2p_2^2+p_1^2u_2^2)\ge0 .
\]
This identity is valid even at a zero of either coordinate.
Since \(s|M_0|/D_*\to0\), we have
\(\widehat R''=P''-C_A+o(D_*)\) by \eqref{weights}, while
\(\widehat R,\widehat R'=o(D_*)\) by \eqref{contact}.
Consequently only \(-G^3A\widehat R''\) contributes to the
normalized second derivative of \(-G^3A\widehat R\).
Since \(P''/D_*\) stays bounded, replacing \(A\) by \(P\)
in the product \(-AP''\) costs \(o(D_*^2)\). We obtain
a lower bound \(G^3(2A^2-B^2+AC_A)\) in the limit.
Adding the two angular terms in \eqref{regularT} gives the
lower bound
\begin{equation}\label{angle}
 \left((2G^3+k_1G'')\lambda^2+
                  k_2 W^2T_*(N)-O(\sigma)\right)a^2
\end{equation}
in the normalized units. Here and below \(|B|\le C\sigma|a|\)
and \(|C_A|\le C\sigma^2|a|\).
The coefficient can be made uniformly positive even with
\(2G^3\) replaced by \(\delta_0G^3\) for any prescribed
\(\delta_0>0\). In fact \(G''\ge2-4G\) is uniformly positive
for \(G\le1/4\). On \(G\ge1/4\), \(G^3\ge1/64\) and
\(|G''|\le2\). Choosing \(k_1>0\) small thus makes
\(\delta_0G^3+k_1G''\) uniformly positive. Then choose
\(k_2>0\) small by \eqref{drift}, and finally \(\sigma\)
small to absorb the \(O(\sigma)\) error. We specify
\(\delta_0\) below so that the same choices work in all cases.
Here \(|a|/D_*\) cannot tend to zero, since then \(P/D_*\)
and \(P'/D_*\) would also tend to zero, contradicting
\eqref{normD}.

\paragraph{The remaining circle.}
Suppose both \(G\) and \(s|M_0|/D_*\) have positive limits.
Then \(P_0,P_0'=O(s)\) by \eqref{normD}. After interchanging
the indices \(1,2\) if necessary, \(|p_2|\) is bounded away
from zero. The identities \(P_0=p_1p_2\) and
\(P_0'=u_1p_2+p_1u_2\) give \(p_1,u_1=O(s)\). Thus \(N\) in
the transported frame tends to \(\pm e_1\). On the limiting
circle \(V_*=\partial_N P_0(p)=\pm p_2\), so
\begin{equation}\label{circleeq}
 V_*^2=G,\qquad V_*''=-V_*,\qquad
 v_*=\frac{V_*'}{V_*},\qquad v_*^2=1/G-1 .
\end{equation}
Indeed \(p_2^2+u_2^2=1\) on this circle.

To justify substitution in second derivatives, note first
that \(p_1,u_1=O(s)\) and \eqref{rot} give
\(P_0^{(j)}=O(s)\) for \(0\le j\le3\).
Resolving the full gradient along \(N,\nu,p\) gives
\[
 G-V_*^2=(P_0')^2+4P_0^2 .
\]
The right side and its first two derivatives are \(O(s^2)\).
Since \(G\) stays bounded below on the sequence, the coefficient
\(V_*/\sqrt G\) differs from \(\operatorname{sign}(V_*)\)
by \(O(s^2)\) through order two. The coefficient
\(-P_0'/\sqrt G\) of \(\nu\) and its first two derivatives
are \(O(s)\). Even after differentiating \(\nu\) twice in
spatial coordinates the error is \(O(s/c^2)=o(1)\).
Thus in values and the first two derivatives we may replace
\(n_*\) by \(\operatorname{sign}(V_*)N\). Also \(\Theta=1\)
near the point for small \(c\). By oddness of \(L,L_2\) and
evenness of \(\chi\), the limiting substitutions are
\[
 Y_0\rightsquigarrow Y_\infty=s M_0V_*L(N),\qquad
 \chi_*\rightsquigarrow\chi(\lambda(N)),\qquad
 (L^2,LL_2)(n_*)\rightsquigarrow(L^2,LL_2)(N).
\]
For the first substitution we work in the normalized units
above, keeping \(sM_0/D_*\) constant when differentiating.

The second derivative at \eqref{contact} satisfies
\begin{equation}\label{rpp}
 \widehat R''=-(2+2v_*^2)A+2v_* B-C_A+Y_\infty
\end{equation}
in the normalized limit. In fact, writing \(w_*=u_2/p_2\)
before taking the limit and eliminating \(u_1\) from the
derivatives of \(P=M_0p_1p_2\) gives
\[
 P''=-(2+2w_*^2)P+2w_*P',\qquad w_*\longrightarrow v_* .
\]
On the limiting circle we have
\[
 \left(\frac{d^2}{d\tau^2}-2v_*\frac{d}{d\tau}
             +2+2v_*^2\right)(sM_0\lambda V_*)
       =sM_0 V_*(\lambda+\sigma^2 W^2\lambda)=Y_\infty,
\]
where \(d/d\tau\) denotes the primed derivative.
Indeed \(V_*'=v_*V_*\), \(V_*''=-V_*\) and
\(\lambda''=\sigma^2 W^2\lambda\). Apply the same operator
to \(R=P+s\lambda V-A\) and use \eqref{weights} and
\eqref{contact} to obtain \eqref{rpp}.

\paragraph{Two quadratic forms.}
First set \(1-\chi_*=1\) and omit the terms with
\(d_1,d_2,\kappa\). In the second derivatives of the terms
with \(G^3\), temporarily set \(B,C_A,L_1,L_2\) equal to zero
while retaining \(A,Y_\infty\) in \eqref{rpp}. After division
by \(G^3\) the resulting form in \((A,Y_\infty)\) has
matrix \(\mathsf M_0+v_*^2 \mathsf M_1\), where
\[
 \mathsf M_0=\begin{pmatrix}2&-11/12\\-11/12&53/125\end{pmatrix},
 \qquad
 \mathsf M_1=\begin{pmatrix}2&-1\\-1&133/250\end{pmatrix}.
\]
Indeed \((V_*^k)''/V_*^k=k(k-1)v_*^2-k\). Hence the
quadratic form before substituting the constants is
\begin{align*}
 &(-A+\alpha Y_\infty)\big(-(2+2v_*^2)A+Y_\infty\big)\\
 &\qquad+\gamma_0(42v_*^2-7)AY_\infty
       +\tfrac{d_0}{2}(56v_*^2-8)Y_\infty^2 ,
\end{align*}
where the first term follows from \eqref{rpp}. The determinants are
\[
 \det\mathsf M_0=139/18000,\qquad
 \det\mathsf M_1=8/125 .
\]
Both matrices are positive definite. Their least eigenvalues
are bounded below by the ratios of their determinants to
their traces, each greater than \(b_3=1/400\). Thus the
lower bound for this part is
\(b_3G^3(1+v_*^2)(A^2+Y_\infty^2)\).
To compare this form with the one for positive \(\sigma\),
keep the current values of \(A,Y_\infty\) and the circle
motion fixed and restore the derivatives of \(\lambda,L\).
For \(|\lambda|\ge r_0>0\) and sufficiently small \(\sigma\)
we have \(|L|\ge r_0/2\). Hence
\[
 |B|+|C_A|\le C_{r_0}\sigma|A|,\qquad
 |L_1|+|L_2|\le C_{r_0}\sigma|L|.
\]
In particular \(Y_\infty'=v_*Y_\infty+sM_0V_*L_1\) and
\(Y_\infty''=-Y_\infty+sM_0V_*(2v_*L_1+L_2)\).
Together with \((G^3)'=6v_*G^3\) and \eqref{rpp}, these
identities bound the change from the frozen calculation by
\(C_{r_0}\sigma G^3(1+v_*^2)(A^2+Y_\infty^2)\).

Take \(\sigma\) small enough that the error costs at most
half of \(b_3G^3(1+v_*^2)(A^2+Y_\infty^2)\). Use
\(\delta_0=b_3/4\) in \eqref{angle} and choose \(k_1,k_2>0\)
as in that estimate, independently of \(r_0\). These choices
also work for the preceding cases. After adding the two
angular terms we obtain a lower bound by a fixed positive
multiple of
\[
                    a^2+G^3(1+v_*^2)Y_\infty^2
\]
for the expression with \(1-\chi_*=1\) on \(|\lambda|\ge r_0\),
for sufficiently small \(\sigma\) depending on \(r_0\).

On \(|\lambda|\le2r_0\), instead set \(1-\chi_*=0\) for the
calculation. By \eqref{drift}, \(k_2 W^2T_*\) is bounded
below by a positive constant when \(r_0\) is small enough.
The term with \(k_1\) costs at most \(Ck_1(r_0+\sigma)^2a^2\).
Apart from \(\alpha G^3Y_\infty^2\), the terms in
\(G^3(-A+\alpha Y_\infty)\widehat R''\) are bounded in absolute
value by
\[
 C(r_0+\sigma)^2a^2+
        C(r_0+\sigma)G^3(1+v_*^2)|aY_\infty|.
\]
Here \(1+v_*^2=G^{-1}\). Thus the mixed term is bounded
by \(C(r_0+\sigma)\sqrt G\,|a|\,G^{3/2}|Y_\infty|\).
By Young's inequality one can absorb it using half of the
term \(\alpha G^3Y_\infty^2\) at cost \(C(r_0+\sigma)^2 a^2\).
Choosing \(r_0\) small after \(k_1,k_2\), and then \(\sigma\)
small, leaves a positive multiple of \(a^2+G^3Y_\infty^2\).

In the transition \(r_0\le|\lambda|\le2r_0\), put
\(\chi=\chi(\lambda(N))\) in the limiting expressions.
Ignoring derivatives of the cutoff, the convex combination
of the two estimates controls
\[
                 a^2+G^3(1+(1-\chi)v_*^2)Y_\infty^2 .
\]
Let \(E_0=G^3(\gamma_0 A Y_\infty+d_0Y_\infty^2/2)\). Since \(|L|\ge r_0/2\)
there, \(|E_0|\le C_{r_0}G^3(a^2+Y_\infty^2)\) and
\(|E_0'|\le C_{r_0}G^3(1+|v_*|)(a^2+Y_\infty^2)\).
For a nonnegative smooth function \(f\) with bounded second
derivative, Taylor's inequality gives
\(|f'|^2\le2\sup|f''|\,f\). Applying this in the scalar argument
to \(1-\chi\), we obtain along the motion
\[
            |\chi'|\le C_{r_0}\sigma\sqrt{1-\chi},\qquad
            |\chi''|\le C_{r_0}\sigma^2 .
\]
The additional terms are \(-2\chi'E_0'-\chi''E_0\).
Their absolute value is bounded by \(C_{r_0}\sigma\)
times the last controlled quantity. Indeed \(Gv_*^2\le1\)
bounds the coefficient of \(a^2\), and
\(2\sqrt{1-\chi}|v_*|\le1+(1-\chi)v_*^2\)
bounds that of \(G^3Y_\infty^2\). Decreasing \(\sigma\)
absorbs the error throughout the transition.

\paragraph{Removing the last zeros.}
The result so far controls \(a^2+G^3Y_\infty^2\) uniformly. Reserve a
fixed coefficient \(b_4>0\) on \(G^3Y_\infty^2=s^2 M_0^2 G^4 L^2\).
For sufficiently small \(d_1>0,\ d_2=d_1^{3/2}\), and then
small \(\sigma>0\), there is \(b_5>0\) for which the following
inequality holds on the circle.
\begin{align}
 b_4G^4 L^2+\tfrac{d_1}{2}(G^5L^2)''
      +d_2(G^6 L L_2)''
  \ \ge\ b_5(G^4 L^2+G^5 L_1^2+G^6 L_2^2).
 \label{last}
\end{align}
All functions \(L_i\) here are evaluated at the spatial \(N\).
In fact put \(X_i=G^{2+i/2}L_i\) for \(0\le i\le2\).
By \eqref{monomial} and the product rule,
\[
 \left|\tfrac12(G^5L^2)''-X_1^2\right|
      \le C(X_0^2+|X_0 X_1|+|X_0 X_2|).
\]
For the other derivative the exact remainder is
\begin{align*}
 (G^6 LL_2)''-X_2^2
   ={}&(G^6)''LL_2+2(G^6)'(L_1L_2+LL_3)\\
      &+G^6(2L_1L_3+LL_4).
\end{align*}
Here \((G^6)'=O(G^{11/2})\), \((G^6)''=O(G^5)\).
The terms without \(L_3,L_4\) thus cost at most
\(C(|X_0X_2|+|X_1X_2|)\).
The others cost at most \(C\sigma\sum_{i=0}^2 X_i^2\),
since \(|L_3|+|L_4|\le C\sigma D_L\) and \(G\le1\).
Apply Young's inequality to the mixed terms using a fixed
fraction of \(b_4 X_0^2\) for those containing \(X_0\) and
of \(d_1 X_1^2\) for the remaining product \(d_2|X_1 X_2|\).
The costs are \(O(d_1^2)X_1^2\) and
\(O(d_1^2+d_2^2+d_2^2/d_1)X_2^2\). They are absorbed
by \(d_1 X_1^2\) and \(d_2 X_2^2\), respectively, because
\(d_2=d_1^{3/2}\). Decreasing \(\sigma\) then absorbs the
terms with \(L_3,L_4\), proving \eqref{last}.
Multiplying by \(s^2M_0^2\) gives precisely the two remaining
terms in \eqref{regularT} and the reserved term, in the limit.
Strict positivity follows from \(D_L>0\), since here \(G\) and
\(s|M_0|/D_*\) have positive limits.

We finish by recording the order of choices. The matrices
determine \(b_3\), so we can first choose \(k_1,k_2\), then
\(r_0\) and the cutoffs. The bounds on the circle hold with
a fixed \(b_4>0\) for all sufficiently small \(\sigma\).
Choose \(d_1,d_2\) as above, and now fix any sufficiently
small \(\sigma>0\) satisfying all the preceding estimates.

On the compact set of limits satisfying \eqref{contact}
and \(G\ge1/20\), the sum with \(\kappa=\Lambda=0\)
is strictly positive by the two cases with \(G>0\).
The coefficient of \(\kappa\) is bounded there, so one
sufficiently small \(\kappa>0\) preserves strict positivity.
For \(0<G<1/20\) that coefficient is nonnegative by
\eqref{radial}, and for \(G=0\) we proved positivity for
every \(\kappa>0\). Thus the whole set \eqref{contact}
has been covered. Choose \(\Lambda\) by the compactness
argument preceding \eqref{contact}. A sequence of nonpositive
values with \(c\downarrow0\) would now yield a limit with
\(R/D_*\to0\) and a strictly positive normalized correction,
contradicting the lower bound for
\((S_0+\omega T_{\rm reg}'')/(\omega D_*^2)\).

Finally take \(c>0\) sufficiently small and fix it. The
unnormalized expression \(S_0+\omega T_{\rm reg}''\)
is continuous on the compact set of base frames, oriented
fiber frames, \(0\le r\le r_*\), and
\(M_0^2+x^2+y_1^2+a^2=1\), using the regular formulas also
at the ends of this parameter space. This includes \(D_*=0\),
which was handled separately. The strict inequality just
proved therefore gives a positive minimum on that set. Its
restriction to the regular flags is the claimed uniform
bound. This does not assert that the correction itself
descends to a single value on a singular orbit.
\end{proof}

\section{The two singular orbits and the metric}\label{finish}

The regular estimate uses a frame that need not extend to
a singular orbit. We replace the correction near each such
orbit by one involving only the intrinsic moments. Fix
\(\sigma\) and the coefficients of Lemma~\ref{reglemma}. For
small \(c>0\), define on the entire fiber
\begin{equation}\label{end}
    \mathcal T_{\rm end}=\mathcal T_0+
                         \omega k_2\sigma^{-2}T_*(Z).
\end{equation}
There are constants \(b_6>0\) and \(C_6\ge0\) such that
on all limiting data with \(m=0\), without normalization,
\begin{equation}\label{endestimate}
 F_0^2-\frac{c^2}{K}(F_0')^2+\mathcal T_{\rm end}''
     \ \ge\ b_6(x^2+y_1^2+a^2)-C_6 |v|^2 .
\end{equation}
Indeed for \(v=0\) we have \(P=V=U_1=0\), \(R=-A\)
and \(x'=-y_1\). The coefficient of \(a^2\) in the lower
bound \eqref{initialbound} with the extra term in \eqref{end}
is at least
\[
        b_1\mu\lambda^2+
         \omega k_2 W^2 T_*(N)-C_0\omega c^{2-3\epsilon/2}.
\]
After division by \(\omega\), the positive term
\(b_1(\mu/\omega)\lambda^2\) dominates off any fixed
neighborhood of \(\lambda=0\) as \(c\downarrow0\).
On a sufficiently small fixed neighborhood the drift term
\(k_2 W^2T_*(N)\) is uniformly positive by \eqref{drift}.
Thus, decreasing \(c\) if necessary, the restriction to \(v=0\)
is bounded below by \(2b_6 |z|^2\) for
\(z=(x,y_1,a)\) and some \(b_6>0\) depending on the fixed
parameters. The coefficients of the quadratic form in
\((z,v)\) are smooth on the compact geometric data, since
\(\mathcal T_{\rm end}\) uses no orbit frame. The remaining
terms therefore have absolute value at most
\(C(|z||v|+|v|^2)\le b_6|z|^2+C_6|v|^2\), proving
\eqref{endestimate}.

On the regular part, Lemma~\ref{reglemma} gives
\begin{equation}\label{regestimate}
 F_0^2-\frac{c^2}{K}(F_0')^2+
     (\mathcal T_0+\omega T_{\rm reg})''
        \ \ge\ b_7(x^2+y_1^2+a^2+|v|^2)
\end{equation}
for some \(b_7>0\), uniformly in \(r\). We now choose a smooth
cutoff \(\xi\) on \([0,r_*]\) with \(0\le\xi\le1\), identically
one near both ends and supported in very short end intervals.
Set
\begin{equation}\label{cut}
 \mathcal T=(1-\xi(r))(\mathcal T_0+\omega T_{\rm reg})
                         +\xi(r)\mathcal T_{\rm end}.
\end{equation}
The first summand is defined to be zero near the singular
orbits, where \(1-\xi\) vanishes identically. On the regular
set the limiting parallel transport is a rotation, so it
preserves \(r\) for the entire geodesic. Consequently
\(\xi'=\xi''=0\) along this transport. At the ends the same
is true because the cutoff is constant there. The expression
in \eqref{goal} before the fiber Hessian is therefore the
convex combination, with weights \(1-\xi,\xi\), of the
left sides of \eqref{regestimate} and \eqref{endestimate}.

Choose a smooth nonnegative function \(\varphi\) supported
in \((r_*/3,2r_*/3)\) with integral one. Set
\[
 I_\xi=\int_0^{r_*}\xi(s)\,ds,\qquad
 H_0(r)=(C_6+1)\int_0^r(r-s)\big(\xi(s)-I_\xi\varphi(s)\big)\,ds .
\]
Then \(H_0(0)=H_0'(0)=0\) and, with ordinary derivatives
in the distance coordinate,
\begin{equation}\label{H0}
 H_0''(r)=(C_6+1)\big(\xi(r)-I_\xi\varphi(r)\big).
\end{equation}
The integral of this second derivative vanishes, so
\(H_0'(r_*)=0\). Near either endpoint \(H_0\) is a constant
plus \((C_6+1)/2\) times squared distance to the end orbit.
It thus gives a smooth function on all of \(F\). Its Hessian
on a normal vector at the end is \((C_6+1)|v|^2\), by testing
on the normal geodesic. In the regular set the normal is the
unit speed \(\partial_r\) of Lemma~\ref{normal}, giving
\(H_0''(r)|v|^2\) on \(m=0\).

Since \(b_7,C_6\) and \(\varphi\) are fixed, we can take
the supporting intervals of \(\xi\) so short that they miss
the support of \(\varphi\) and satisfy
\[
           (C_6+1)\|\varphi\|_\infty I_\xi<b_7/2 .
\]
The coefficient of \(|v|^2\) in the resulting lower bound is
\[
 (1-\xi)b_7-\xi C_6+H_0''=(1-\xi)b_7+\xi-(C_6+1)I_\xi\varphi .
\]
Off the support of \(\varphi\) this is at least \(\min(b_7,1)\),
and on that support it is at least \(b_7/2\). Each of the
other three squares has coefficient at least \(\min(b_6,b_7)\).
Thus on \eqref{norm} the left side of \eqref{goal} is at least
\(\min(b_6,b_7/2,1)>0\), including every normal direction
at each of the two singular orbits.

\begin{proof}[Proof of Theorem~\ref{cpmetric}]
Use \eqref{conn}, \eqref{mom}, \eqref{Rhat}, \eqref{initial},
\eqref{regularT}, \eqref{end} and \eqref{cut} for actual
\(h,\delta>0\). Use \(Z=h\Pi_p m/\delta\), including in
\(T_*(Z)\), and \(A=e\cdot Z\). The quantity \(Y_0\) uses the
linear extension of \(M_0\) from Lemma~\ref{normal}.
The factors \(1-\xi\) and \(\Theta\) remove neighborhoods
of the two singular orbits and of \(G=0\), respectively, from
all terms that need the corresponding regular data. Thus
\(\mathcal T\) is a smooth quadratic form in \(v\) on the
whole vertical bundle, independent of the direction \(b\).
Polarization and \eqref{prescription} give the symmetric
tensor \(T\), and \eqref{H0} gives \(U=\delta^2H_0(r)\).

In fact \eqref{ineq} holds for every sufficiently small
\(h>0\) and every \(0<\delta\le h^2\), with all previous
choices fixed. Otherwise choose \(h_i\downarrow0\),
\(0<\delta_i\le h_i^2\) and a violating flag for each pair.
Every term of \eqref{ineq} is quadratic in \(v\), so rescale
the vector to satisfy \eqref{norm}. The base frames, fiber
points and vectors with \(|v|\le1\) range over a compact set.
Passing to a subsequence, these data and \(x,y_1,a\) converge.
Moreover
\[
 |m|^2=\delta_i^2(x^2+y_1^2)+(\delta_i/h_i)^2a^2
        \le h_i^4+h_i^2\longrightarrow0 .
\]
The limit therefore satisfies \(m=0\) and \eqref{norm}.
By the smooth equations following \eqref{dynF}, \(f/\delta_i\)
and \((f/\delta_i)'\) converge to \(F_0,F_0'\), respectively,
and \(\mathcal T''\) converges to its limiting value. Here
the cutoffs are fixed smooth functions throughout the sequence.
Their derivatives can be taken before passing to the limit,
even for a limit point on a singular orbit, since in a whole
neighborhood of that orbit only \(\mathcal T_{\rm end}\)
is used. The fiber Hessian is also continuous. Thus division
of the nonpositive left sides of \eqref{ineq} by \(\delta_i^2\)
gives a nonpositive limit in \eqref{goal}, contradicting the
uniform lower bound.

Fix such \(h,\delta\). The connection, \(T\) and \(U\) are
now fixed smooth data, so Proposition~\ref{test} applies
with \(t>0\) sufficiently small. This gives the required metric
on the standard smooth product.
\end{proof}

\section{Identification of the products}\label{identify}

\begin{proof}[Proof of Proposition~\ref{simplemodels}]
Since \(\pi_1(M)\) is finite, the universal cover \(Y=\widetilde M\)
is a closed simply connected four-manifold.
It is orientable and \(H_1(Y;\mathbb Z)=0\). Poincar\'e
duality gives \(H_3(Y;\mathbb Z)=0\), and the universal
coefficient theorem gives
\[
 H_2(Y;\mathbb Z)\cong H^2(Y;\mathbb Z)
       \cong\operatorname{Hom}(H_2(Y;\mathbb Z),\mathbb Z).
\]
In particular \(H_2\) is free and the intersection form is
unimodular.

Suppose \(b_2(Y)=1\). After a choice of orientation the
intersection form is \([1]\). An orientation-reversing deck
transformation would identify this form with \([-1]\), which
is impossible. Every orientation-preserving deck transformation
acts by \(1\) or \(-1\) on \(H_2(Y;\mathbb Z)\), so its
Lefschetz number is \(2\pm1\ne0\). It has a fixed point and
is therefore the identity. This proves \(M=Y\).
For a generator \(z\in H^2(Y;\mathbb Z)\), let
\(f\colon Y\to\mathbb{CP}^\infty=K(\mathbb Z,2)\)
represent \(z\). By cellular approximation \(f\) takes
values in \(\mathbb{CP}^2\). It induces an isomorphism in
degree two and also in degree four since
\(\langle z^2,[Y]\rangle=1\). These are the only nonzero
positive cohomology groups on either side. All homology
groups are free, so \(f\) is an integral homology equivalence.
It is a homotopy equivalence by the simply connected
Whitehead theorem and is simple since \(\operatorname{Wh}(1)=0\).

Suppose \(b_2(Y)=0\). Then \(Y\) is an integral homology
four-sphere. Collapsing the complement of an open four-disk
gives a degree-one map \(Y\to S^4\), which is again a simple
homotopy equivalence. If the cover has \(d\) sheets, then
\(2=\chi(Y)=d\chi(M)\), so \(d=1\) or \(2\). For \(d=1\)
we already have the required map.

For \(d=2\), \(\pi_1(M)\cong C_2\). The deck involution has
no fixed point and hence has Lefschetz number zero. Its degree
on \(Y\) must therefore be \(-1\), so \(M\) is nonorientable.
We first construct a homotopy equivalence in the reverse
direction. Map the one-skeleton of \(\mathbb{RP}^4\) to a
loop generating \(\pi_1(M)\). The map extends over the
two-cell since the square of the loop is nullhomotopic.
The remaining obstructions vanish since
\(\pi_i(M)=\pi_i(Y)=0\) for \(i=2,3\).
The resulting map \(g\colon\mathbb{RP}^4\to M\) induces
an isomorphism on fundamental groups. In particular
\(g^*w_1(M)=a\), the generator of
\(H^1(\mathbb{RP}^4;\mathbb F_2)\), which is also
\(w_1(\mathbb{RP}^4)\).

For a manifold \(Z\), let \(\mathcal O_Z\) be its integral
orientation system. Choose an identification
\(g^*\mathcal O_M\cong\mathcal O_{\mathbb{RP}^4}\) and
define \(d_g\in\mathbb Z\) by
\(g_*[\mathbb{RP}^4]=d_g[M]\) in
\(H_4(M;\mathcal O_M)\). Reduction modulo two gives
\[
 1=\langle a^4,[\mathbb{RP}^4]_2\rangle
  =(d_g\bmod 2)\langle w_1(M)^4,[M]_2\rangle .
\]
Thus \(d_g\) is odd. Let \(p\colon Y\to M\) be the double
cover. With compatible local orientations,
\(p_*[Y]=2[M]\) in twisted homology, since each sheet
contributes \(+1\) in a small evenly covered disk. Pinch
off an \(S^4\) in a disk of \(\mathbb{RP}^4\), keep \(g\)
on the first summand, and on \(S^4\) use the composite
of a map of degree \(k\) to \(Y\simeq S^4\) with \(p\).
Such a based map exists for every \(k\), by composing a
degree-\(k\) self-map of \(S^4\) with a homotopy inverse
of the collapse map. The pinch sends the twisted fundamental
class to the sum of the two fundamental classes, using the
orientation at the pinch point on the new sphere. Thus
the new degree is \(d_g+2k\), with no change on \(\pi_1\).
Taking \(k=(1-d_g)/2\), we obtain a map \(g_1\) of degree one.

Lift \(g_1\) to a map \(\widetilde g_1\colon S^4\to Y\)
between the orientation covers. Both covering projections
have twisted degree two, so the commutative covering square
gives \(2\deg\widetilde g_1=\pm2\). Hence the lift is an
integral homology equivalence between simply connected spaces
and thus a homotopy equivalence. The covering projections
induce isomorphisms on all higher homotopy groups, so
\(g_1\) induces isomorphisms on those groups as well as on
\(\pi_1\). Whitehead's theorem gives a homotopy inverse
\(f\colon M\to\mathbb{RP}^4\), which is simple because
\(\operatorname{Wh}(C_2)=0\) \cite{Mil}.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{curvature}]
Let \(f:M\to X\) be the simple homotopy equivalence of
Proposition~\ref{simplemodels}. The manifolds \(S^4\) and
\(\mathbb{CP}^2\) are orientable. For \(X=\mathbb{RP}^4\)
let \(\ell\) be the tautological real line bundle and
\(a=w_1(\ell)\). Since
\(TX\oplus\mathbb R\cong\operatorname{Hom}(\ell,\mathbb R^5)
\cong5\ell\), we have \(w(TX)=(1+a)^5\) and
\(w_2(X)=\binom{5}{2}a^2=0\) over \(\mathbb F_2\).
Thus in each of the three cases Corollary~\ref{homeo} gives a
diffeomorphism
\[
 \Phi_q\colon S^q\times M\longrightarrow S^q\times X
 \qquad(q\ge2).
\]
For \(q=2\), equip \(S^2\times X\) with the metric \(g_X\)
constructed in Theorem~\ref{cpmetric} if \(X=\mathbb{CP}^2\),
or with the metric of Liu and Xu~\cite[Theorem~1.1, \(m=1\)]{LX4}
if \(X=S^4\) or \(\mathbb{RP}^4\).
The pullback \(g_M=\Phi_2^*g_X\) makes \(\Phi_2\) an isometry.
For every two-plane \(\sigma\subset T_{(p,m)}(S^2\times M)\),
\[
 \sec_{g_M}(\sigma)=\sec_{g_X}(d\Phi_2\,\sigma)>0 .
\]
Finally, on a closed positively curved four-manifold the
minimum sectional curvature \(\kappa_0\) is positive, so
\(\operatorname{Ric}\ge3\kappa_0 g\). Bonnet--Myers implies
that the fundamental group is finite, proving the last assertion.
\end{proof}

\paragraph{An alternative for the nonorientable case.}
The middle row also follows from the homeomorphism
classification of Hambleton, Kreck and Teichner
\cite[Theorem~3]{HKT}. In that row the orientation cover
is a homotopy four-sphere, so \(M\) is nonorientable with
\(\pi_1(M)\cong C_2\) and \(\chi(M)=1\).
In the classification, the only examples of Euler characteristic
one are \(\mathbb{RP}^4\) and its star partner. Indeed, the
circle sum of \(r\) copies of \(\mathbb{RP}^4\) has Euler
characteristic \(r\), since the pieces removed and their
boundaries have Euler characteristic zero. A connected sum
with \(S^2\times S^2\) increases it by two, and all other
families in the list have Euler characteristic at least two.
The star construction preserves the Euler characteristic and
changes the Kirby--Siebenmann invariant \cite[p.~651]{HKT}.
Thus the star partner of \(\mathbb{RP}^4\) is not smoothable.
It follows that \(M\) is homeomorphic to \(\mathbb{RP}^4\).

For such a homeomorphism \(f\), Chapman's theorem gives
simplicity and the vanishing topological normal invariant gives
\(u(f)=0\). Lemma~\ref{top} then gives \(a(f)\in A_2(X)\),
so Lemma~\ref{disk} applies. This proof of the middle row
uses neither the degree-two lifting argument nor the computation
of \(\kappa_2\) in \eqref{surgeryprojection}.

\paragraph{Scope.}
The diffeomorphism in Theorem~\ref{stable} is homotopic to
the map in \eqref{map}. It need not preserve the coordinate
projections. Pulling back the metric requires only a diffeomorphism
of the smooth products. In particular we need no classification
of smooth structures on the topological four-sphere or on real
projective four-space.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Chongqing University of Technology}\par
\smallskip
\begin{tabular}{@{}ll@{}}
Kefeng Liu & \href{mailto:kefengliu@cqut.edu.cn}{\texttt{kefengliu@cqut.edu.cn}}\\[2pt]
Hao Xu & \href{mailto:haoxu@cqut.edu.cn}{\texttt{haoxu@cqut.edu.cn}}
\end{tabular}
\end{minipage}
\end{document}